\documentclass[pdflatex,sn-mathphys-num]{sn-jnl}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{tikz}
\definecolor{ink}{RGB}{21,55,83}
\definecolor{sea}{RGB}{0,102,107}
\definecolor{rust}{RGB}{160,60,28}
\hypersetup{pdftitle={The number of hard ball collisions in fixed and growing dimension},
 pdfauthor={Alec Shelley},
 pdfkeywords={Hard balls, billiards, elastic collisions, collision bounds, sphere packings},
 pdfdisplaydoctitle=true,bookmarksnumbered=true,bookmarksdepth=2,
 colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea}
\theoremstyle{thmstyleone}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\cuts}{\mathcal C}
\newcommand{\cF}{\mathcal F}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\eps}{\varepsilon}
\newcommand{\wt}{\widetilde}

\newcommand{\KL}{\mathcal D}
\newcommand{\A}{\mathcal A}
\newcommand{\ind}{\mathbf 1}

\allowdisplaybreaks[1]
\makeatletter
\newcommand{\ps@submission}{%
  \let\@oddhead\@empty\let\@evenhead\@empty
  \def\@oddfoot{\hfil\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\begin{document}

\title[Hard ball collisions in fixed and growing dimension]{The number of hard ball collisions\\in fixed and growing dimension}
\author*{\fnm{Alec} \sur{Shelley}}\email{\href{mailto:ams01@stanford.edu}{ams01@stanford.edu}}
\affil{\orgdiv{Department of Applied Physics}, \orgname{Stanford University},\\
\orgaddress{\city{Stanford}, \state{CA} \postcode{94305}, \country{USA}}}

\abstract{\unboldmath We study the maximum number of elastic collisions of $n$ identical
hard balls moving freely in $d$ dimensions. We assume that
collisions are binary and occur at distinct times. In the plane,
$n$ disks can collide exponentially many times. Even in this case,
it remains open whether some constant $C$ bounds the number of
collisions by $C^n$.

We show that the maximum grows faster than any exponential
in $n$ whenever $d$ tends to infinity with $n$, however slowly.
For all sufficiently large $n$ and $d$, we construct trajectories
with at least $\exp(cn\min\{d,\log n\})$ collisions for an absolute
constant $c>0$. In particular, dimension $\lceil\log n\rceil$
suffices for $n^{cn}$ collisions.

We also improve the upper bounds on the logarithm of the maximum
collision count. In each fixed dimension we reduce the bound from
$O_d(n\log n)$ to $O_d(n\log\log n)$. Uniformly in dimension we reduce it
from $O(n^2\log n)$ to $O(n(\log n)^2)$. For intermediate dimensions
we obtain the bound $O(nd\log n)$.}

\keywords{Hard balls, billiards, elastic collisions, collision bounds, sphere packings}

\maketitle
\pagestyle{submission}
\thispagestyle{submission}

\section{Introduction}

In each fixed dimension $d\ge2$, is there a constant $C_d$ such that
$n$ identical hard balls moving freely in $\R^d$ have at most $C_d^n$
elastic collisions? This is open even for disks in the plane. We show that if
the dimension tends to infinity with $n$, however slowly, the maximum
collision count grows faster than any fixed exponential in $n$.

Consider $n$ identical balls of unit mass and unit diameter in $\R^d$, moving freely between perfectly elastic collisions.
We count collisions on finite time intervals, assuming that each collision
involves just two balls and has positive normal impulse. We exclude simultaneous
collisions. Write $M(n,d)$ for the supremum of the counts over all such
finite histories. Throughout the paper $\log$ denotes the natural logarithm
unless a base is specified. Put $L(x)=\log(2x)$ and $\ell(x)=\log\log(4x)$ for $x\ge1$.

\begin{theorem}\label{main}
There are absolute constants $c,C>0$ and integers $n_0,d_0$ such that
for $n\ge2$ and $d\ge1$,
\begin{equation}\label{up}
 \log M(n,d)\le Cn\min\{4^d\ell(n),\,dL(n),\,L(n)^2\}.
\end{equation}
For $n\ge n_0$ and $d\ge d_0$,
\begin{equation}\label{low}
 \log M(n,d)\ge cn\min\{d,\log n\}.
\end{equation}
\end{theorem}

For fixed $d$, the first term in \eqref{up} gives
$M(n,d)\le(\log(4n))^{O_d(n)}$. It remains the smallest term when
$d=o(\log\log n)$. Once $d/\log\log n\to\infty$, the smaller of
$dL(n)$ and $L(n)^2$ determines the bound, with the transition at
$d=L(n)$. Together these last two terms put the estimates for
$\log M(n,d)$ within a factor of order $\log n$ for all $d\ge d_0$.

The lower bound reaches $n^{cn}$ collisions at $d=\lceil\log n\rceil$.
It also constrains a possible exponential bound in fixed dimension.
If $M(n,d)\le C_d^n$ for all sufficiently large $n$ depending on $d$,
then \eqref{low} forces $\log C_d\ge cd$ for $d\ge d_0$.
By embedding Qiu's planar example \cite[Theorem~1]{Qiu} in higher
dimensions, we can extend \eqref{low} to all $d\ge2$ after decreasing $c$.

\subsection{The number of pairs}
The fixed-dimensional bound in \eqref{up} comes from counting the
unordered pairs of balls that collide at least once. Write $m$ for
their number in a given history. On each short interval in
Section~\ref{global}, a packing argument gives at most $4^d$ partners
per ball, so $m\le 4^d n/2$ on that interval. The bound in terms of
$m$ holds in every dimension and on intervals of arbitrary length.

\begin{theorem}\label{pairs}
A history with $m\ge1$ distinct colliding pairs has at most
$\exp(Cm\ell(m))$ collisions, for an absolute $C$.
The histories giving \eqref{low} can be chosen with
$m\le Cn\min\{\log n,d\}$.
\end{theorem}

The construction in Section~\ref{construct} shows how often a single
pair can collide. A walk of length $L$ uses at most $2L-1$ distinct
pairs, and by Lemma~\ref{ref} the last pair alone collides at least
$2^L\ge 2^{(m+1)/2}$ times. Thus the upper bound in Theorem~\ref{pairs}
is sharp up to a factor of order $\ell(m)$ in the exponent.

\paragraph{Remark.}
Fix a sufficiently small $\alpha>0$. For large $n$, a history with at
least $n^{\alpha n}$ collisions requires
\[
 m\ge c_\alpha\,\frac{n\log n}{\ell(n)}
 \qquad\text{and}\qquad
 d\ge \frac{\log\log n-\log\ell(n)-O_\alpha(1)}{\log 4}.
\]
The first inequality follows from Theorem~\ref{pairs} and
$\ell(m)\le\ell(n^2)\le C\ell(n)$. For the second, \eqref{up} gives
$4^d\ge c_\alpha\log n/\ell(n)$. The construction attains this collision
count with $m=O(n\log n)$ and $d=\lceil\log n\rceil$ simultaneously.
Thus the least possible dimension lies between orders $\log\log n$
and $\log n$.

\subsection{Earlier bounds and proof ideas}

For identical hard balls, the bound of Burago, Ferleger and Kononenko
\cite{BFK} is $(32n^{3/2})^{n^2}$ in every dimension
\cite[eq.~(2.1)]{Burdzy}. We reduce its logarithm from $O(n^2\log n)$
to $O(n(\log n)^2)$.

Fix the initial centers and the pairs that collide on a short interval.
If we give the balls independent standard Gaussian velocities, what
is the probability $p$ that all these pairs initially move apart?
Almost surely some permutation of the velocities achieves this, so
$p\ge1/n!$. We bound the original collision count by
$n^{O(1+\log(1/p))}$ (Sections~\ref{cone}--\ref{samplesec}).
Each pair gives one linear inequality on the velocities. The rank
of this system yields the $O(nd\log n)$ bound (Section~\ref{rankarg}).

For fixed $d$, Burdzy \cite[Sections~1 and~4]{Burdzy} obtained
$n^{O_d(n)}$ by exploiting how few partners each ball can have on
a short interval. The difficulty is to count repeated encounters.
A nearly tangential collision can transfer arbitrarily little
momentum, so a bound on total impulse alone cannot do this.

Suppose we repeatedly halve the collision list and keep a random half.
Each pair can disappear only once. We use mutual information to
measure how much the missing pairs tell us about which half we kept.
Together with a comparison of path lengths inspired by \cite{BFK},
this bounds the number of halvings (Sections~\ref{actionsec}--\ref{recover}).

Section~\ref{global} adapts a packing argument of Bosch and Shelley
to extend all three bounds to arbitrary times. This
self-contained argument costs a factor of at most $\exp(Cn)$.

Burago and Ivanov \cite[Theorems~1.1 and~2.4]{BI} obtained at least
$2^{\lfloor n/2\rfloor}$ collisions in dimension three and $2^{n-1}-1$
in dimension $n-1$. Qiu \cite[Theorem~1]{Qiu} obtained
$2^{\lfloor n/2\rfloor}$ in the plane for $n\ge3$.
Burago and Ivanov's three-dimensional packing has $n-1$ touching
pairs. We let a walk in the contact graph revisit balls along new
edges. This gives $\Theta(n\min\{d,\log n\})$ contacts with the angles
their reflection argument requires (Sections~\ref{construct}--\ref{last}).

\section{Reduction to a short interval}\label{global}

Write $q=(q_1,\ldots,q_n)$ for the centers and $v$ for the velocity
in the Euclidean space $(\R^d)^n$. For $e=\{i,j\}$ fix an order and put
$q_e=q_i-q_j$ and $v_e=v_i-v_j$. Let $a_e(u)$ have entries $u,-u$ at
$i,j$ and zero elsewhere. At impact $|q_e|=1$. The scalar impulse $J$
and the jump of the configuration velocity are
\begin{equation}\label{law}
 J=-q_e\cdot v_e^->0,\qquad v^+-v^-=J a_e(q_e).
\end{equation}
In particular $|v|$ stays constant and $q\cdot(v^+-v^-)=J$.
Below, $c,C$ denote positive absolute constants that can change from
one occurrence to the next.

A \emph{short} history on $n$ balls has configuration speed at most
one and duration at most $n^{-1000}$.

\begin{proposition}\label{short}
For a short history of $N$ collisions on $m$ distinct pairs,
\begin{align}
 \log(1+N)&\le CndL(n),                              \label{shrank}\\
 \log(1+N)&\le CnL(n)^2,                             \label{shuni}\\
 \log(1+N)&\le C\big(L(n)+m\ell(n)\big).              \label{shpair}
\end{align}
\end{proposition}

The reduction from arbitrary times to short intervals adapts the geometric
packing argument of Bosch and Shelley \cite[Theorem~3.2 and Lemma~3.3]{BS}
for collision systems. For hard balls the centers stay a unit distance apart
at impact. We give a self-contained proof that uses their proximity after
normalization. The angular estimate is also used by Burdzy and Duarte
\cite[Lemma~4.2]{BD}.

\paragraph{Reduction.}
Fix $d$ and let $H_s\ge0$ be nondecreasing in $s$. Suppose that for each
$s\ge2$, every history on $s$ balls of configuration speed at most one
and duration at most $s^{-1000}$ has at most $\exp(H_s)$ collisions.
Then every history on $n$ balls has at most $\exp(H_n+Cn)$ collisions
over an arbitrary interval, for an absolute $C$. The same implication
holds with a fixed upper bound on the number of distinct colliding pairs,
since this restriction passes to isolated subsystems.

\begin{proof}
Induct on $n$ with $B_n=n\exp(An+H_n)$ for a large absolute $A$.
Two balls collide at most once. Subtract the center of mass motion.
If the remaining configuration speed vanishes there are no collisions.
Otherwise rescale time to make it one. Write $r=|q|$ and $u=q/r$.

On flights $q\cdot v$ has derivative one. At an impact \eqref{law} gives
an increase of $J$. Thus $r^2$ is convex. The times with $r\le16^n$ form an
interval of length at most $2\cdot16^n$, by $|q\cdot v|\le r$ at the ends.
Divide it into $O(16^n n^{1000})$ short pieces, assigning boundary hits
once. The short interval bound gives a total of at most $B_n/2$ there
for $A$ sufficiently large.

On flights the angle $\phi$ between $q$ and $v$ satisfies
$|u'|=-\phi'=\sin\phi/r$, including the case of radial motion. At impacts
$\phi$ decreases since $q\cdot v$ increases while $r$ and $|v|$ are
unchanged. Hence $u$ has length at most $\pi$. On each of the two
possible tails mark every collision by its arclength parameter on $u$,
retaining all marks on constant portions. The two normalized centers at
a mark have distance $1/r\le16^{-n}$.

Put $\eta_s=16^{s-n}/2$. At each mark fix one participant $a$. Among sets $S$
containing the colliding pair choose one maximal under inclusion subject to
\[
          \sum_{i\in S}|u_i-u_a|^2\le\eta_s^2,\qquad s=|S|.
\]
The pair qualifies. The full set does not, since its sum is
$1+n|u_a|^2$ by centering and $|u|=1$.

An outside label within $5\eta_s$ of a member of $S$ could be added.
Indeed its distance to $u_a$ would be at most $6\eta_s$, so the new
sum would be at most $37\eta_s^2<\eta_{s+1}^2$. Relative coordinates
are $\sqrt2$-Lipschitz in arclength. Thus within arclength $\eta_s$ of
the mark on this tail, the gap from $S$ to its complement stays above
$2\eta_s>16^{-n}$. This window corresponds to an interval of time on
which the $s$ balls evolve in isolation.

Give each mark a closed interval of radius $\eta_s/2$. Repeatedly
select a remaining mark of largest $s$ and remove it along with all
marks whose intervals and label sets both meet its own. A removed mark
lies within arclength $\eta_s$ of the selected one. Its set has size at
most $s$ and hence diameter at most $2\eta_s$ at that mark. Since the
set meets $S$, the gap estimate puts it entirely in $S$. Induction
therefore bounds the number removed in this step by $B_s$.

At each arclength value the selected intervals covering it have disjoint
label sets. Each interval extends at most $1/64$ past either endpoint
of the tail, since $s\le n-1$. Integrating the sum of the sizes of these
sets gives $\sum_{\rm selected}s\eta_s\le n(\pi+1/32)$ on each tail.
Multiplying by the largest $B_s/(s\eta_s)$ and adding the two bounds
gives at most
\[
 4n(\pi+1/32)\max_{2\le s<n}16^{n-s}B_s/s
 \le 4(\pi+1/32)\,16e^{-A}B_n
\]
collisions on the tails, by monotonicity of $H_s$ for $A>\log16$.
Increasing $A$ makes this at most $B_n/2$ and closes the induction.
Finally $B_n\le\exp(H_n+(A+1)n)$.
\end{proof}

\begin{proof}[Proof of the upper bounds assuming Proposition~\ref{short}]
Fix an upper bound $m\ge1$ for the number of colliding pairs. On a short
interval for $s$ balls, centers of colliding pairs start at distance at
most $1+2s^{-1000}$. Around the neighbors of any one center, the open
balls of radius $1/2$ are disjoint and lie in a ball of radius
$3/2+2s^{-1000}$. Comparing volumes gives at most $4^d$ neighbors.
Thus Proposition~\ref{short} allows us to take
\[
          H_s=C\big(L(s)+\min\{m\ell(s),\,4^d s\ell(s),\,sdL(s),\,sL(s)^2\}\big).
\]
Taking $m=\binom n2$ in the reduction proves \eqref{up}. For
Theorem~\ref{pairs}, first discard all balls that never collide. At
most $2m$ balls remain. Since $\ell(2m)\le C\ell(m)$, the reduction
gives the stated bound.
\end{proof}

\section{Impulses on a short interval}\label{impulse}

Until the end of Section~\ref{recover} we work on a short history.
It suffices to prove Proposition~\ref{short} for sufficiently large $n$.
For the remaining sizes, append stationary balls far away to reach a
fixed large $n_0$ and divide into pieces of length at most $n_0^{-1000}$.
The number of pieces and the count on each are bounded by absolute constants.
We assume at least one hit. Put $T=n^{-1000}$, let $x$ be the initial position,
and let $E$ be the set of all $m$ pairs that collide. For $e\in E$ put
\[
 u_e=x_e/|x_e|,\qquad a_e=a_e(u_e),\qquad h_e(t)=q_e(t)\cdot v_e(t).
\]
Here and below $a_e$ without an argument is the reference vector.
Since $e$ collides somewhere in the interval, $|q_e(t)-u_e|\le4T$.

A block is a consecutive list of collisions, also called hits. Choose one
regular time, called a slot, in each intervening flight, and use the two
endpoints for the outer slots. Each block has the time interval between
its bordering slots. We use one-sided velocities at an outer endpoint if
needed. Write $F(I)$ for the pairs in a block $I$, $\lambda_e(I)$ for the
sum of impulses on $e$ in $I$, $S_I=\sum_e\lambda_e(I)$, and $W_I$ for
the net change of configuration velocity. We use the same notation on
subintervals with regular endpoints. On flights $h_e'=|v_e|^2$.
Over a block $I$ the sum of the absolute jumps of any $h_e$, $e\in E$,
is at most $3S_I$, since $|q_e|\le1+4T$ and a jump of impulse $J$
changes $v_e$ by at most $2J$. Set $R=4n^{3/2}$.

\begin{lemma}\label{basic}
For every block $I$,
\begin{equation}\label{dilation}
                  S_I\le R|W_I|.
\end{equation}
If $e$ hits on both sides of a
regular time $t$ in $I$, then $|h_e(t)|\le3S_I$.
If $P,K$ are adjacent blocks and $F(K)\subseteq F(P)$, then
$S_K\le C n^3 S_P$.

Let $r_I$ be one plus the longest run in $I$ omitting some member of $F(I)$,
allowing the empty run. Every subblock $J$ of at least $2r_I$ hits satisfies
\[
 S_J\ge S_I/(100R^2).
\]
\end{lemma}
\begin{proof}
Center $x$ separately on the components of the graph with edges $F(I)$.
The resulting vector has norm at most $2n^{3/2}$, since each edge has
length at most $1+2T$. Its pairing with each jump is at least half the
scalar impulse, by the bound on $|q_e-u_e|$. Summing proves the first claim.

On a subinterval $K$ beginning at $t$ the relative velocity of any pair
changes by at most $2S_K$. At a later hit of $e$ at time $s$ in $K$,
\begin{align}
 q_e(s)\cdot v_e(t)
 &\ge h_e(t)+(s-t)(|v_e(t)|^2-2S_K|v_e(t)|)\notag\\
 &\ge h_e(t)-T S_K^2.\label{cubic}
\end{align}
The left side is at most $2S_K$ since the incoming normal velocity is
negative. As $S_K\le 2R$, this gives $h_e(t)\le3S_I$ for $K\subseteq I$.
Reverse time for the opposite sign.

The same estimate gives a comparison at the scale of an arbitrarily
small net change. By conservation of speed and \eqref{cubic},
\[
 -|W_K|^2/2=v(t)\cdot W_K
 \ge\sum_e\lambda_e(K)h_e(t)-T S_K^3,\qquad
 T S_K^3\le 2TR^3 |W_K|^2\le |W_K|^2/4 .
\]
For adjacent $P,K$ as in the lemma, suppose $P$ comes first, by time
reversal if necessary. At their common slot $t$, each $e\in F(K)$
satisfies $h_e(t)\ge-4S_P$ by comparison with an outgoing hit in $P$.
The last display gives $S_K^2/(4R^2)\le |W_K|^2/4\le4S_PS_K$.

Finally choose a slot in $J$ between two runs of $r_I$ hits each. Every member of
$F(I)$ hits on both sides in $J$, so all $|h_e|$ there are at most $3S_J$.
Take $K$ to be the side of this slot in $I$ with $S_K\ge S_I/2$, reversing
time if necessary. The last display gives $S_I^2/(16R^2)\le3S_I S_J$.
\end{proof}

\subsection{Selecting times with small normal velocities}

The next lemma is used for both \eqref{shrank} and \eqref{shuni}.
We divide by collision count. Neither the duration of a cell nor the
size of its impulses has a prescribed lower bound.

\begin{lemma}\label{reps}
Divide a block into $n^{160}$ nonempty consecutive cells. One can select
$n^{36}$ cells $J_i$ in time order and regular times $\tau_i$ in them so
that, for every $i\ne j$, the total impulse $S$ between $\tau_i$ and
$\tau_j$ is positive and
\begin{equation}\label{sample}
       |h_e(\tau_i)|\le 4n^{-90}S \quad(e\in F(J_i)).
\end{equation}
\end{lemma}

\begin{proof}
Group $n^4$ successive cells into each block and $n^{120}$ successive
blocks into each group. In every group there is a block $B$ such that
\[
 S_B\le n^{-90}\min\{S_{\rm before},S_{\rm after}\},
\]
where the two sums refer to the blocks strictly before and after $B$
in that group.

Indeed, if this fails, locate the first block at which the cumulative
impulse reaches half the total. On the longer side of that block, read
from the outside towards it, reversing time if necessary. The prefix
before any block on this side has impulse at most the suffix after it.
Thus adding each block multiplies the prefix impulse by at least
$1+n^{-90}$. Divide the side into runs of $n^{100}$ blocks and a
possible remainder. After the first full run, each further full run
has impulse greater than $Cn^3$ times the entire earlier prefix, since
$(1+n^{-90})^{n^{100}}-1>Cn^3$. By Lemma~\ref{basic} each such run
introduces a pair not seen in that prefix. There are more than $n^2$
such runs, a contradiction.

In the chosen block $B$ ignore the first and last cells in which each
pair occurs. This excludes at most $2\binom n2$ cells, so some $J_i$
remains. Take any regular time $\tau_i$ in it. Every pair in $F(J_i)$
hits on both sides of $\tau_i$ in $B$, giving $|h_e(\tau_i)|\le3S_B$.
Between two chosen times lie the entire suffix after the earlier
chosen block in its group and the entire prefix before the later one
in its group. Both have positive impulse and the defining inequalities
for the chosen blocks prove \eqref{sample}.
\end{proof}

\section{The rank of the contact equations}\label{rankarg}

For \eqref{shrank} we prove the slightly more precise bound
\[
           \log(1+N)\le C(n+r)\log(2n),
           \qquad r=\dim\spn\{a_e:e\in E\}.
\]
Indeed $r\le d(n-1)$ since all rows annihilate translations.
The aim is to retain a polynomial fraction of the hits in a shorter
block and reduce a determinant by a polynomial factor. We will add a
time coordinate to the rows to account for motion on flights.

\subsection{A probability from the determinant}

For rows $b_e$ and sets $H\subseteq F$, let
\[
     D_H=\Id+n^{40}\sum_{e\in H} b_e b_e^\top,\qquad
                p_F(H)=\det D_H/\det D_F.
\]
Here the vectors appearing in outer products are columns.
Two elementary facts about this ratio are useful.
\begin{lemma}\label{dpp}
There is a random subset $Y$ of $F$ with
$\Prob(Y\subseteq H)=p_F(H)$ for every $H\subseteq F$. Moreover
\[
             p_F(H)\,D_F\preceq D_H\preceq D_F .
\]
In particular, if $k\ge2n^2$ sets $H_i$ each have $p_F(H_i)\ge1/n$,
some two with distinct indices satisfy $p_F(H_i\cap H_j)\ge1/(2n^2)$.
\end{lemma}
\begin{proof}
Use the finite determinantal distribution
\[
 \Prob(Y=A)=\frac{n^{40|A|}\det(\langle b_e,b_f\rangle)_{e,f\in A}}
                    {\det D_F}\qquad(A\subseteq F),
\]
with empty minor one. By Cauchy--Binet the numerators for $A\subseteq H$
sum to $\det D_H$. Taking $H=F$ gives the normalization.
All eigenvalues of $D_F^{-1/2}D_H D_F^{-1/2}$ are in $(0,1]$,
so each is at least their product. For the last assertion let
$X$ count the $H_i$ containing $Y$. Then
$\E X^2\ge(\E X)^2\ge k^2/n^2$. At most $k$ of this sum comes
from diagonal terms.
\end{proof}

\subsection{Freezing the flight term}

Fix a nonempty block $P$. Include the isolated balls in the
component partition of $F(P)$. Subtract at each vertex its
component's mean velocity. These means are constant on $P$.
The norm $U$ of the remaining configuration velocity is constant,
positive and at most one. Suppose that
\begin{equation}\label{frozen}
                       S_P\le n^{-100}U .
\end{equation}
For $e\in F(P)$ take
\[
       d_e=|v_e(\inf P)|^2/U^2,\qquad b_e=(a_e,d_e).
\]
Both endpoints of $e$ lie in the same component, so $0\le d_e\le2$,
and throughout $P$
\[
          \big||v_e|^2-U^2 d_e\big|\le C n^{-100} U^2.
\]
Indeed relative velocities vary by at most $2S_P$.
For regular times $s<t$ in $P$ put $W=W_{[s,t]}$, $S=S_{[s,t]}$,
$\Delta=t-s$ and $z=(W,\Delta U^2)$. Integration on flights and
summation at hits give
\begin{equation}\label{slope}
 h_e(t)-h_e(s)=b_e\cdot z+O\big(T S+n^{-100}\Delta U^2\big)
                  \qquad(e\in F(P)).
\end{equation}
Here replacing $q_e$ by its initial unit direction in a pairing
with a velocity jump costs at most $C T$ times the scalar impulse.
Both errors in \eqref{slope} scale with the interval being tested.

Every cell $J\subseteq P$ whose pairs have the component partition
of $P$ contains a pair with $d_e\ge n^{-3}$. Indeed, let $v_{\max}$ be the
largest relative speed on $F(J)$ at the start of $P$. Paths within the
components bound each centered velocity by $nv_{\max}$. Hence
$U\le n^{3/2}v_{\max}$. For any such pair with $d_e\ge n^{-3}$ we
have $|v_e|^2\ge U^2/(2n^3)$ during $P$ for large $n$.

\begin{lemma}\label{rankcell}
Use the rows $b_e=(a_e,d_e)$ in the determinant of Lemma~\ref{dpp}.
Divide a block $I\subseteq P$ with the same component partition into $n^{160}$ nonempty consecutive cells.
For sufficiently large $n$ some cell $J$ either has a strictly
finer component partition or satisfies
\begin{equation}\label{rankdrop}
               p_{F(I)}(F(J))<1/n .
\end{equation}
\end{lemma}

\begin{proof}
Assume that all partitions stay the same and all ratios are
at least $1/n$. Take the $n^{36}$ cells and times of Lemma~\ref{reps}.
Designate in each cell a pair with $d_e\ge n^{-3}$. Some common pair
$e_*$ is designated at least $n^{34}$ times. Within this subcollection
apply Lemma~\ref{dpp} to the sets $F(J_i)$ with $F=F(I)$.
Thus for two indices $i<j$,
\[
 H=F(J_i)\cap F(J_j),\qquad p_F(H)\ge1/(2n^2).
\]
Use \eqref{slope} between $s=\tau_i$ and $t=\tau_j$.
By \eqref{sample}, the values of $h_e$ at both samples are bounded by
$4n^{-90}S$ on $H$, with $S>0$. Since $e_*\in H$, the increase of
$h_{e_*}$ on flights is at least $\Delta U^2/(2n^3)$. Its total jump
variation is at most $4S$, giving $\Delta U^2\le Cn^3S$.
Consequently $|z|\le Cn^3S$ and \eqref{slope} gives
$|b_e\cdot z|\le C n^{-90} S$ for $e\in H$.
Use the matrix comparison in Lemma~\ref{dpp} to obtain
\[
 z^\top D_F z\le 2n^2 z^\top D_H z
      =2n^2\left(|z|^2+n^{40}\sum_{e\in H}|b_e\cdot z|^2\right)
      \le C n^8 S^2 .
\]
Hence every member of $F$ satisfies $|b_e\cdot z|\le Cn^{-16}S$.
In particular $a_e\cdot W\le Cn^{-16} S$, since the final coordinate
contributes $\Delta U^2 d_e\ge0$. The vector $W$ is within $C T S$
of a sum of these $a_e$ with nonnegative coefficients totaling $S$.
This gives $|W|^2\le C(n^{-16}+T) S^2$, contradicting
\eqref{dilation} for large $n$.
\end{proof}

\subsection{Cost of the successive restrictions}

\begin{proof}[Proof of \eqref{shrank}]
Use the potentials
\[
 \Psi(F)=\log\det\Big(\Id+n^{40}\sum_{e\in F}a_e a_e^\top\Big),
               \qquad \widetilde\Psi(F)=\log\det D_F.
\]
The first is fixed throughout. It is nonnegative, nonincreasing
under restriction, and at most $C r\log n$ since there are at most
$n^2$ vectors of squared length two. The second is used during
a block satisfying \eqref{frozen}, with its own fixed additional
coordinate. On all sublists in that block,
\begin{equation}\label{rankone}
                    \Psi(F)\le \widetilde\Psi(F)\le \Psi(F)+C\log n .
\end{equation}
Indeed on the Gram matrix indexed by $F$ this is addition of
$n^{40}(d_e)_{e\in F}(d_e)_{e\in F}^\top$ to a matrix bounded
below by the identity. The determinant ratio is at most
$1+n^{40}\sum_{e\in F} d_e^2$.

Start with the full list. Whenever the component partition strictly
refines, start again with the current block, retaining the original
reference vectors $a_e$. At each start take $U$ for that block.
By \eqref{dilation} the total impulse is at most $8n^{3/2}U$.
Divide the list into $O(n^{102})$ consecutive blocks of impulse at
most $n^{-100}U$, permitting single hits above that threshold in
blocks of their own. To see the bound, cut greedily at the threshold,
so that any two adjacent blocks have combined impulse above it.
Retain a longest block by count. This costs $O(\log n)$ in the
logarithm of the count. Stop at a singleton or restart if the
partition has strictly refined. Otherwise the component means and
$U$ are unchanged, and the retained block can be taken as $P$ in
\eqref{frozen}.

Within this block keep its lifted rows fixed. As long as the current
block has at least $n^{160}$ hits, divide it into that many cells
of counts differing by at most one. Retain a cell given by
Lemma~\ref{rankcell}. This costs at most $\log(2n^{160})$ in the
logarithm of the count. Restart if the partition strictly refines.
Otherwise the potential $\widetilde\Psi$ drops by more than $\log n$.
If the count falls below $n^{160}$, stop.

There are at most $n$ starts since the partition always refines.
By \eqref{rankone}, the sum of the drops in fixed lifted potentials
during all these stages is at most $C(r+n)\log n$. Indeed the
unlifted drops telescope with possible skipped restrictions, and
each start adds at most $C\log n$. There are only $O(r+n)$
restrictions paid for by potential drops. Together with the restart costs and the final block of fewer than $n^{160}$ hits, this proves the rank estimate.
\end{proof}

\section{The Gaussian measure of the expansion cone}\label{cone}

The preceding argument pays for every independent equation. To prove
\eqref{shuni} we instead measure the set of velocities that increase all
the indicated distances to first order. For $F\subseteq E$ write
\[
 \mathcal C_F=\{g:a_e\cdot g\ge0\ (e\in F)\},\qquad
 L_F=-\log\Prob(G\in\mathcal C_F)
\]
for a standard Gaussian $G$ on configuration space. We will prove
\begin{equation}\label{coneclaim}
 \log(1+N)\le C(1+L_E)\log(2n),\qquad L_E\le\log(n!).
\end{equation}
Indeed consider the event that $G\cdot x$ is maximal among
$G\cdot(\pi x)$ for permutations $\pi$ of the $n$ centers. Its
probability is $1/n!$ by symmetry, since $x_i$ are distinct and
ties have probability zero. Comparing with each transposition
gives $G\cdot a_e\ge0$, proving the second inequality.

For the first inequality we fit a Gaussian mean and covariance to
the cone. The equations at a minimum give two lists of weights on
the pairs. When the minimum barely changes upon restricting the pair
set, both lists have stable moments. We will see that the velocity
changes between the samples of Lemma~\ref{reps} preclude such stability
for every sample.

\subsection{A potential on sets of pairs}

Assume $n$ sufficiently large and put $p=\lceil20\log n\rceil$,
$D=nd$. For a velocity $y\in\R^D$ and an invertible $D\times D$ matrix $P$
define
\[
 t_e=a_e\cdot y,\qquad l_e=|P a_e|,\qquad
       s_e=t_e/l_e,\qquad \phi_e=l_e s_e^{-p}.
\]
For $F\subseteq E$ minimize over $t_e>0$ on $F$, putting
\begin{equation}\label{potential}
 V(F)=\min_{y,P}\bigg\{\frac{|y|^2+\tr(P^\top P)
             -2\log|\det P|-D}{2}+\sum_{e\in F}\phi_e\bigg\}.
\end{equation}
Each term of the objective is
nonnegative, using $b-1-\log b\ge0$ on squared singular values.
The domain is nonempty by taking $y=x$, $P=\Id$. Sublevel sets are
compact since the singular values stay in a compact subset of
$(0,\infty)$, $y$ is bounded and each required $t_e$ stays away from
zero. The potential can only decrease on restricting $F$. We use
symmetric positive definite minimizers, which exist since the objective
depends on $P$ only through $P^\top P$.

\begin{lemma}\label{entropy}
For all $F\subseteq E$, $V(F)\le C(1+L_F)$.
\end{lemma}
\begin{proof}
Condition $G$ on $\mathcal C_F$ and denote the resulting vector
by $X$, its mean by $\mu$ and its covariance by $\Sigma$.
It has positive density on an open set, so $\Sigma$ is positive
definite. Comparison with the Gaussian of mean $\mu$ and
covariance $\Sigma$ gives
\begin{equation}\label{entropyineq}
 \tfrac12(|\mu|^2+\tr\Sigma-\log\det\Sigma-D)\le L_F .
\end{equation}
In detail, for the conditional density $f$, the standard Gaussian
density $g$ and the fitted Gaussian density $h$, one has
$\int f\log(f/g)=L_F$ and $\int f\log(f/h)\ge0$ by Jensen's
inequality. The integral of $\log(h/g)$ against $f$ is the
left side of \eqref{entropyineq} by the first two moments.

For $e\in F$ the random variable $Y=a_e\cdot X$ is nonnegative.
Its tail probability is log-concave by Pr\'ekopa's theorem
\cite[Theorem 3.3]{SW} applied to the marginal in $s$ of
\[
                f(z)\mathbf 1_{\{0\le s\le a_e\cdot z\}}.
\]
For completeness we give the integration argument. Integrating one
coordinate out of a log-concave function preserves log-concavity.
To see this, let $g_0,g_1$ be two slices in this coordinate with finite
positive integrals $A_0,A_1$. Write $g_\lambda$ for the slice at the
convex combination of the other coordinates with weights $1-\lambda,\lambda$,
where $0<\lambda<1$. Let $z_i(t)$ be the quantile of $g_i/A_i$
for $0<t<1$, $i=0,1$. On the interior of each support interval the
slice is continuous and positive, so $z_i'=A_i/g_i(z_i)$.
Put $z=(1-\lambda)z_0+\lambda z_1$. Log-concavity and the arithmetic
and geometric mean inequality give
\[
 g_\lambda(z)z'\ge
      \big(g_0(z_0)z_0'\big)^{1-\lambda}
      \big(g_1(z_1)z_1'\big)^\lambda=A_0^{1-\lambda}A_1^\lambda .
\]
Integrate in $t$ and change variables. Zero integrals are immediate.
In our case each slice is bounded by a constant times a Gaussian in the
integrated variables. Iteration applies since the displayed integrand
in $(z,s)$ is log-concave.

The tail has value one at zero
and at most $1/2$ at $2\E Y$ by Markov's inequality.
It follows that $\Prob(Y\ge2k\E Y)\le 2^{-k}$ for each positive
integer $k$. Thus $(\E Y^2)^{1/2}\le C\E Y$.

Test \eqref{potential} with $P=\Sigma^{1/2}$ and $y=C_0\mu$ for a
sufficiently large absolute $C_0$. The preceding bound gives
$l_e/t_e\le1/2$. Moreover $l_e\le(\E Y^2)^{1/2}
\le C\E Y\le C|\mu|\le C\sqrt{2 L_F}$ by \eqref{entropyineq}.
The sum of the penalties is at most $C n^2 2^{-p}\sqrt{L_F}$.
The first term is at most $C L_F$ by \eqref{entropyineq}.
The empty set has potential zero.
\end{proof}

\subsection{The equations at a minimum}

Set
\[
           c_e=p s_e^{-p-1},\qquad m_e=(p+1)s_e^{-p},
           \qquad\omega_e=l_e m_e .
\]
Differentiating \eqref{potential} with respect to $y$ and to
$P^\top P$ at a minimum gives
\begin{equation}\label{stationary}
  y=\sum_{e\in F} c_e a_e,\qquad
   (P^\top P)^{-1}=\Id+\sum_{e\in F}\frac{m_e}{l_e}a_e a_e^\top.
\end{equation}
In particular $\|P\|\le1$, and with $\theta_e=P a_e/l_e$,
\begin{equation}\label{frame}
           \sum_{e\in F}\omega_e\theta_e\theta_e^\top
                         =\Id-PP^\top .
\end{equation}

\begin{lemma}\label{scale}
At a minimum, $\sum c_e\le n^3$, $s_e\ge c>0$ and
$\|P^{-1}\|\le n^5$. Also if $\omega_e\ge n^{-10}$, then
$s_e\le C$.
\end{lemma}
\begin{proof}
Since $F\subseteq E$, we have $L_F\le L_E\le\log(n!)$ by the permutation
argument in \eqref{coneclaim}. Hence \eqref{potential} and Lemma~\ref{entropy}
give $|y|^2/2\le V(F)\le C(1+L_F)\le C n\log n$.
Translate $x$ separately on the components of $F$, putting one
vertex at the origin in each.
The resulting configuration has norm at most $2n^{3/2}$ and
its pairing with each $a_e$ in $F$ is at least one.
The first equation in \eqref{stationary} yields
$\sum c_e\le 2n^{3/2}|y|\le n^3$. This gives $s_e\ge c$ and
$m_e=(p+1)(c_e/p)^{p/(p+1)}\le C(p+1+c_e)$.
Let $K=\|P^{-1}\|$. Since $l_e\ge \sqrt2/K$,
\[
 K^2\le1+2\sum_e m_e/l_e\le 1+C K n^3.
\]
Finally $\omega_e=(p+1)l_e s_e^{-p}$ and $l_e\le\sqrt2$
give the upper bound on $s_e$ when $\omega_e\ge n^{-10}$.
\end{proof}

\section{Stability of the weights}\label{stability}

For $u\ge0$, $v>0$ let $\KL(u\Vert v)=u\log(u/v)-u+v$, including
$\KL(0\Vert v)=v$. For lists use the sum of these quantities over
all entries.

Fix $F$ with its minimizing $P,y$ and the associated $l_e,\theta_e$.
For a subset $H\subseteq F$ use primes for its minimizing quantities,
with the same row list restricted to $H$. Define measures on $F$
supported on $H$ by
\[
       \alpha_H(e)=l_e c'_e,\qquad
       \nu_H(e)=\frac{l_e^2}{l'_e}m'_e \qquad(e\in H).
\]
In particular $\alpha_F(e)=l_e c_e$, $\nu_F(e)=l_e m_e$.
Define a vector and a positive semidefinite matrix by
\[
         g_H=\sum_e\alpha_H(e)\theta_e,\qquad
         M_H=\sum_e\nu_H(e)\theta_e\theta_e^\top .
\]
By \eqref{stationary},
\begin{equation}\label{moments}
    g_H=P y',\qquad
    M_H=P(P'^\top P')^{-1}P^\top-PP^\top.
\end{equation}
In particular $M_F=\Id-PP^\top$.

\begin{lemma}\label{stable}
Suppose $\delta=V(F)-V(H)\le c_0$ for a sufficiently small absolute
constant. Then
\begin{align}
 |y-y'|+\|M_H-M_F\|&\le C\sqrt\delta,\qquad
                 \alpha_H(e)\le C\nu_H(e),\label{momclose}\\
 \KL(\alpha_H\Vert\alpha_F)+\KL(\nu_H\Vert\nu_F)&\le C p\delta .
                                                        \label{kl}
\end{align}
\end{lemma}

\begin{proof}
Rotate the output of $P$ so it takes the form $T P'$ with $T$
symmetric positive definite. Indeed $T=(P'^{-\top}P^\top P P'^{-1})^{1/2}$
gives the same matrix of pairings of columns. This rotation is
only for comparing the objective values.

In the objective for $H$, subtract from its change from $(y',P')$
to $(y,T P')$ the linear terms at the minimum. Those linear terms
sum to zero since we minimize over all invertible matrices.
The first term of the objective contributes
\[
 \tfrac12|y-y'|^2+\tfrac12\|(T-\Id)P'\|_{\rm F}^2+
                              \tr(T-\Id)-\log\det T ,
\]
where the subscript denotes the Frobenius norm.
For a row put $h(s)=s^{-p}$ and
\[
           E(s,u)=h(s)-h(u)-h'(u)(s-u)\ge0 .
\]
The contribution of a retained row is at least $l_e E(s_e,s'_e)$.
Indeed the function $l h(t/l)$ has derivative $(p+1)(t/l)^{-p}>0$
in $l$, and the change in the norm $|P a_e|$ is at least its
linearization. Using the actual change of norm in the linear term
leaves exactly $l_e E(s_e,s'_e)$. Adding the omitted penalties gives
\begin{equation}\label{slack}
 \tfrac12|y-y'|^2+\tr(T-\Id)-\log\det T
   +\sum_{e\in H}l_e E(s_e,s'_e)+\sum_{e\notin H,\ e\in F}\phi_e
             \le\delta.
\end{equation}
Thus $\|T-\Id\|_{\rm F}\le C\sqrt\delta$ by applying
$t-1-\log t\ge c(t-1)^2$ near one to the eigenvalues.
The first term in $M_H$ in \eqref{moments} is orthogonally
conjugate to $T^2$. Also $\rho_e=l_e/l'_e\in[1/2,2]$ on $H$.
This proves \eqref{momclose}, using $c'_e/m'_e\le C$.
By \eqref{frame} at the smaller set,
\begin{equation}\label{ratios}
 \sum_{e\in H} l'_e m'_e(\rho_e-1)^2
 \le \sum_{e\in H}\omega'_e |(T-\Id)\theta'_e|^2
 \le \|T-\Id\|_{\rm F}^2\le C\delta .
\end{equation}

Here is the scalar calculation for \eqref{kl}. Write
$c(s)=p s^{-p-1}$ and $m(s)=(p+1)s^{-p}$.
For $u,s$ bounded below by the constant in Lemma~\ref{scale},
\[
 \KL(c(u)\Vert c(s))+\KL(m(u)\Vert m(s))\le C p E(s,u).
\]
In fact the derivatives in $s$ on the left are
$(p+1)(c(u)-c(s))/s$ and $p(m(u)-m(s))/s$, respectively.
Use $|m(u)-m(s)|\le 2s|c(u)-c(s)|$, which follows by factoring
out powers of $s$ and comparing $|1-(s/u)^p|$ with
$|1-(s/u)^{p+1}|$. Both derivatives have the sign of
$\partial_s E(s,u)=c(u)-c(s)$. Integrate from $u$ to $s$.

Multiply by $l_e$ and use \eqref{slack}. This gives the retained
terms of \eqref{kl} with $l_e m'_e$ in place of $\nu_H(e)$.
To restore the factor $\rho_e$ use
\[
 \KL(\rho x\Vert z)\le C\KL(x\Vert z)+Cx(\rho-1)^2
             \qquad(1/2\le\rho\le2).
\]
For instance expand the left as
$\rho\KL(x\Vert z)+(1-\rho)(z-x)+x\KL(\rho\Vert1)$.
For $z/x\in[1/2,2]$ use $\KL(x\Vert z)\ge c(z-x)^2/x$ and
otherwise use $\KL(x\Vert z)\ge c|z-x|$. Now apply \eqref{ratios}.
Finally $\alpha_F(e)+\nu_F(e)\le Cp\phi_e$ by $s_e\ge c$, which
pays for every omitted row using \eqref{slack}.
\end{proof}

\subsection{A choice of probabilities}

The next elementary observation will let us work with many samples
without assuming the same equations at each sample.

\begin{lemma}\label{variance}
Let $u_1,\ldots,u_k$ be finite lists of nonnegative weights on a
common finite set and let $u_*$ be a positive reference list.
Fix $0<\epsilon<1$. Suppose $k$ is sufficiently large and
$\KL(u_i\Vert u_*)\le \epsilon(\log k)/10$ for all $i$.
There is a probability law $\pi$ on the indices with
$\max_i\pi_i\le1/2$ such that, writing $\bar u=\E_\pi u_i$,
\begin{equation}\label{var}
 \E_\pi\Big|\sum_e (u_i(e)-\bar u(e))f_e\Big|^2
               \le\epsilon\sum_e\bar u(e)|f_e|^2
\end{equation}
for every list of scalars or Euclidean vectors $f_e$.
\end{lemma}
\begin{proof}
On nonnegative lists $w$ maximize
\[
                Z(w)=\sum_i\exp\big(-\KL(u_i\Vert w)/\epsilon\big).
\]
A positive entry over zero gives infinite divergence, and two zero
entries contribute zero to the divergence. Each summand is continuous,
including at the boundary, and tends to zero at infinity. At a maximum
divide the summands by $Z(w)$ to get $\pi_i$. Since
$Z(w)\ge Z(u_*)\ge k^{9/10}$ and each summand is at most one, every
atom is at most $k^{-9/10}\le 1/2$.

For real $f_e$ vary $w(e)$ to $w(e)\exp(t f_e)$. Terms of infinite
divergence stay identically zero in $Z$. For each remaining term
the first and second derivatives of the divergence at zero are
$\sum_e(w(e)-u_i(e))f_e$ and $\sum_e w(e) f_e^2$.
Vanishing of the first derivative of $Z$ for all $f$ gives $w=\bar u$.
Nonpositivity of its second derivative gives \eqref{var} on dividing
by $Z(w)/\epsilon^2$. Sum over coordinates for vectors.
\end{proof}

\section{Velocity changes between samples}\label{samplesec}

\begin{lemma}\label{cell}
Divide a block $I$ into $n^{160}$ nonempty consecutive cells.
Some cell $J$ satisfies
\begin{equation}\label{drop}
                    V(F(I))-V(F(J))\ge\delta_0
\end{equation}
for an absolute constant $\delta_0>0$.
\end{lemma}

\begin{proof}
Suppose all losses are below $\delta_0$, to be chosen sufficiently
small. Use $F=F(I)$ and its minimizers $P,y$, with $P$ symmetric
positive definite. Let $g=Py$ and $M=M_F=\Id-PP^\top$.

\paragraph{Selecting the cells.}
Use the samples $J_i,\tau_i$ from Lemma~\ref{reps} and write $H_i=F(J_i)$.
Set $g_i=g_{H_i}$,
$M_i=M_{H_i}$, $\alpha_i=\alpha_{H_i}$ and $\nu_i=\nu_{H_i}$.
Lemma~\ref{stable} gives
\begin{equation}\label{close}
   |g_i-g|+\|M_i-M\|\le C\sqrt{\delta_0},\qquad \alpha_i\le C\nu_i .
\end{equation}
We will also need two bounds on the masses.
\begin{equation}\label{mass}
   \sum_e(\alpha_i(e)+\nu_i(e))\le n^4,\qquad
   \sum_{\nu_i(e)>C_1\alpha_i(e)}\nu_i(e)\le n^{-7}.
\end{equation}
In fact $\nu_i(e)=\rho_e^2\omega'_e\le4$ by \eqref{frame}, using
the notation $\rho_e=l_e/l'_e$ and primes for $H_i$.
When $\omega'_e\ge n^{-10}$ the ratio
$\nu_i(e)/\alpha_i(e)=\rho_e (p+1)s'_e/p$ is bounded by
Lemma~\ref{scale}. This proves \eqref{mass} with a suitable $C_1$.

\paragraph{Accounting for the flights.}
For every $e\in F$ put
\[
   \beta_e(i)=|v_e(\tau_i)|^2/l_e,\qquad f_e(i)=h_e(\tau_i)/l_e,
                    \qquad z_i=P^{-1}v(\tau_i).
\]
Let $B_i$ denote the maximum of $\beta_e(i)$ over $e\in H_i$ and
designate one pair attaining it. Define
\[
             \Lambda_i=\sum_e\alpha_i(e)\beta_e(i),\qquad
             r_i=\Lambda_i/B_i
\]
with $r_i=0$ when $B_i=0$. By \eqref{mass}, $0\le r_i\le n^4$.
Keep $k=n^{20}$ samples with the same designated pair $e_*$ and
the same integer part of $n^2r_i$. This is possible since there
are at most $2n^8$ choices. Write $r$ for the left endpoint of
the common bin of length $n^{-2}$.

For two retained indices $i<j$ write $S=S_{[\tau_i,\tau_j]}$,
$W=v(\tau_j)-v(\tau_i)$ and $D_{ij}=|z_j-z_i|$.
Lemma~\ref{reps} gives $S>0$ and \eqref{dilation} gives
$D_{ij}\ge|W|\ge S/(4n^{3/2})$. With $\xi=n^{-60}$ we have
\begin{align}
 |f_e(j)-f_e(i)-\theta_e\cdot(z_j-z_i)-\beta_e(i)(\tau_j-\tau_i)|
           &\le \xi D_{ij}                          &&(e\in F),\label{aff}\\
 |f_e(i)|&\le \xi D_{ij}                            &&(e\in H_i).\label{zero}
\end{align}
These bounds hold in either order. For \eqref{aff} integrate the
flight derivative, which differs from $|v_e(\tau_i)|^2$ by at most
$8S$, and sum the jumps, replacing the directions by the references
at a total cost $O(T S)$. Then use $l_e\ge n^{-5}$.
For \eqref{zero} use \eqref{sample}.
The common pair $e_*$ belongs to both sets. Applying
\eqref{aff}--\eqref{zero} to this pair, and also comparing the
relative velocities directly, gives
\begin{equation}\label{flight}
 B_i|\tau_j-\tau_i|\le 2D_{ij},\qquad
          |B_i-B_j|\le C n^5 D_{ij}.
\end{equation}
Indeed $B_i$ and $B_j$ use the same denominator $l_{e_*}$.

Finally, for $i<j$,
\begin{equation}\label{order}
 0\le g\cdot(z_j-z_i),\qquad
 |P(z_j-z_i)|^2\le C D_{ij}\,g\cdot(z_j-z_i).
\end{equation}
To see this, $W=\sum_e\lambda_e a_e+O(TS)$ with
$\lambda_e\ge0$ and $\sum_e\lambda_e=S$.
Now $g\cdot(z_j-z_i)=y\cdot W=\sum_e\lambda_e t_e+O(TS|y|)$,
where $t_e\ge c l_e\ge c n^{-5}$. It is therefore at least
$\frac12\sum_e\lambda_e t_e>0$. Also
$a_e\cdot W\le l_e D_{ij}\le C t_e D_{ij}$.
Multiply this last inequality by $\lambda_e$, sum and absorb
the $O(TS|W|)$ error to obtain \eqref{order}.

\paragraph{Centering the samples.}
Choose a sufficiently small absolute $\epsilon>0$ and then
$\delta_0$ sufficiently small. Apply Lemma~\ref{variance} to the
concatenated lists $(\alpha_i,\nu_i)$ with reference
$(\alpha_F,\nu_F)$, using \eqref{kl} and
$Cp\delta_0\le\epsilon(\log k)/10$.
Use expectations with the resulting law $\pi$, and set
\[
  u_i=z_i-\E z_i,\quad a_i^*=\tau_i-\E\tau_i,\quad
  A=\E|u_i|^2,\quad d_i^2=\sum_j\pi_j D_{ij}^2,\quad
  f_e=\E f_e(i).
\]
Here $A>0$ since the samples are distinct and $\max\pi_i\le1/2$,
and $\E d_i^2=2A$.
For $e\in H_i$ we have
\begin{equation}\label{centered}
  |f_e+\theta_e\cdot u_i+\beta_e(i)a_i^*|\le 3\xi d_i .
\end{equation}
Average \eqref{aff} in $j$ and use \eqref{zero} for $j\ne i$,
of total probability at least $1/2$. Also by \eqref{flight}
\begin{equation}\label{width}
 B_i |a_i^*|\le2d_i,\qquad
     |(\Lambda_i-\Lambda_*)a_i^*|\le Cn^{-2}d_i,\qquad \Lambda_*=r\,\E B_i\ge0 .
\end{equation}
For the second bound use $|r_i-r|\le n^{-2}$,
$|B_i-\E B_i|\le Cn^5d_i$, $r\le n^4$ and $|a_i^*|\le T$.

Write $\Xi^2=\E(\Lambda_* a_i^*)^2$. We claim that
\begin{align}
 \sum_e(\bar\alpha(e)+\bar\nu(e)) f_e^2
                          &\le C(A+\Xi^2),\label{norms}\\
 \E\Big|\sum_e\alpha_i(e) f_e+g\cdot u_i+\Lambda_* a_i^*\Big|^2
                          &\le C(\delta_0+n^{-4})A,\label{error1}\\
 \E\Big|\sum_e\nu_i(e)\theta_e f_e+M u_i\Big|^2
                          &\le C(\delta_0+n^{-4})A+C \Xi^2.\label{error2}
\end{align}
Indeed $\E\sum_e\nu_i(e)(\theta_e\cdot u_i)^2
=\E u_i^\top M_i u_i\le2A$ by \eqref{close}. For the flight terms
\eqref{mass} gives
\[
     \sum_e\nu_i(e)\beta_e(i)\le C_1 \Lambda_i+n^{-7}B_i .
\]
Thus the contribution of the squares of $\beta_e(i)a_i^*$ to the
$\nu_i$ sum is at most
$B_i|a_i^*|(C_1 \Lambda_i+n^{-7}B_i)|a_i^*|$.
Use \eqref{width} and average to obtain \eqref{norms} from
\eqref{centered}. For \eqref{error1} sum \eqref{centered} with
weights $\alpha_i$, use \eqref{close} and replace $\Lambda_i a_i^*$
by $\Lambda_* a_i^*$ using \eqref{width}.
For \eqref{error2} sum against $\nu_i(e)\theta_e$.
The flight term has norm at most $(C_1\Lambda_i+n^{-7}B_i)|a_i^*|$,
which gives the asserted bound by \eqref{width}. In these
estimates multiplying the error in \eqref{centered} by the total
weight costs at most a factor $n^4$.

\paragraph{Contradiction.}
Put $\gamma=\epsilon+\delta_0+n^{-4}$.
First apply \eqref{var} on the $\alpha$ coordinates to $f_e$,
using zeros on the other coordinates. Equations \eqref{norms}
and \eqref{error1} imply
\[
       \E|g\cdot u_i+\Lambda_* a_i^*|^2\le C\gamma A+C\epsilon \Xi^2
\]
since the quantity on the left inside the norm has mean zero.
Its cross term is nonnegative by \eqref{order} and $\Lambda_*\ge0$,
as one sees by taking two independent indices and multiplying
the two differences. Absorb $C\epsilon \Xi^2$ to conclude
\[
              \E|g\cdot u_i|^2+\Xi^2\le C\gamma A .
\]
Next apply \eqref{var} on the $\nu$ coordinates to $\theta_e f_e$.
Using \eqref{norms} and \eqref{error2}, and $\E M u_i=0$, gives
$\E|M u_i|^2\le C\gamma A$. Since $P$ is symmetric and
$M=\Id-PP^\top$,
\[
           \E|P u_i|^2
           =A-\E\,u_i^\top M u_i\ge (1-C\sqrt\gamma)A .
\]
On the other hand take two independent samples, use
\eqref{order} in chronological order and bound the scalar product
by its absolute value. Cauchy--Schwarz gives
\[
     2\E|P u_i|^2\le
       C(2A)^{1/2}\big(2\E|g\cdot u_i|^2\big)^{1/2}
       \le C\sqrt\gamma A .
\]
These inequalities are incompatible for small enough $\epsilon$,
then small enough $\delta_0$ and sufficiently large $n$.
\end{proof}

\begin{proof}[Proof of \eqref{coneclaim} and \eqref{shuni}]
Start with the full list. While there are at least $n^{160}$ hits,
partition the current block into that many cells with counts
differing by at most one, and retain a cell given by
Lemma~\ref{cell}. This costs at most $\log(2n^{160})$ in the
logarithm of the count and decreases the potential by at least
$\delta_0$. Hence
\[
       \log(1+N)\le C(1+V(E))\log(2n).
\]
Lemma~\ref{entropy} now gives the first inequality of \eqref{coneclaim}.
The second follows from the permutation argument in Section~\ref{cone}.
Since $\log(n!)\le n\log n$, this proves \eqref{shuni}.
\end{proof}

\section{Repeated pairs force a large impulse}\label{actionsec}

It remains to prove the estimate \eqref{shpair} in terms of $m$.
Continue to use the notation of Section~\ref{impulse}. We bisect the
list of hits, following the nested blocks containing a uniformly
chosen hit. Each pair can disappear only once along this path.
If the path is too long, we find a block in which few pairs disappear
under further bisections. On that block Lemma~\ref{action} forces a
large impulse on a single pair. In Section~\ref{recover} we derive
the opposite inequality by comparing two descendants of that block.

\subsection{Bisection by collision count}

From now on a node of the bisection tree is a block $I$ of $N$ hits,
with $N$ a power of two. Its two children are its two halves in hit order.
For a hit $x'$ in $I$ write $I_j(x')$ for the descendant containing it
after $j$ bisections. Define
\[
 \delta_j(I)=\frac1N\sum_{x'\in I}|F(I)\setminus F(I_j(x'))|.
\]
We will use two depths and a tolerance,
\[
 h=\lceil80\log_2\log n\rceil,\qquad b=\lceil200\log_2 n\rceil,\qquad
 \kappa=10^{-12}.
\]
In particular $h<b$ for sufficiently large $n$.

\begin{lemma}\label{action}
Suppose $N\ge 2^b$, $\delta_h(I)\le\kappa$ and
$\delta_b(I)\le(\log n)^2$. Then $r_I\le N/100$. Every consecutive
segment $K$ of at least $N/100$ hits in $I$ satisfies
\[
 \max_e\lambda_e(K)>(\log n)^6 |W_K|.
\]
\end{lemma}
\begin{proof}
All but at most $2N2^{-h}$ hits of a run missing a pair lie in whole
depth-$h$ descendants missing that pair. Hence
$r_I\le1+(\kappa+2^{1-h})N\le N/100$.

Suppose that $K$ violates the impulse conclusion. Write $M$ for its number
of hits, $[u,v_*]$ for its time interval, and $S,W,\lambda_e$ for its
impulse data and net velocity change. By Lemma~\ref{basic}, $|W|>0$.
The following path comparison is motivated by \cite{BFK}. For any
configuration $y$ with $y\cdot W\le S$,
\[
 |q(v_*)-y|+|q(u)-y|\ge (v_*-u)|q'|.
\]
Indeed $(q-y)\cdot q'$ has derivative $|q'|^2$ on flights and its jumps
sum to $S-y\cdot W\ge0$. By Cauchy--Schwarz every path between the same
endpoints through $y$ in the same time has action $\int |q'|^2$ at least
that of the given path.

Split $K$ into sixteen intervals at slots, with hit counts differing by
at most one. On each, the excess of action over its chord $p$ is the
integral of $|q'-p'|^2$. Choose an interval $[a,z]$ of least excess $E_0$.
Each interval contains a nonzero jump, so $E_0>0$. For $a<t<z$ set
$\theta=(t-a)(z-t)/(z-a)$. We claim
\begin{equation}\label{actionineq}
 |W|\sqrt{\theta E_0}<q(t)\cdot W-S
 \le\sum_e\lambda_e\big(|q_e(t)|-1\big).
\end{equation}
If the first inequality failed, some $y$ in the comparison halfspace
would be within $\sqrt{\theta E_0}$ of $q(t)$. Interpolation gives
$|q(t)-p(t)|\le\sqrt{\theta E_0}$. The broken chord through $y$ at time
$t$ has excess $|y-p(t)|^2/\theta\le4E_0$. All sixteen chords together save
at least $16E_0$ before this extra cost.
This contradicts the path comparison. The second inequality follows by
pairing $q(t)$ with the individual jumps.

Choose a slot $t$ uniformly in the middle half of $[a,z]$ in hit order.
For $1\le w\le M/100$ let $J_w$ run from the $w$th preceding hit to the
$w$th following hit. For every pair that hits on both sides of $t$ in $J_w$,
\[
 \frac{|q_e(t)|-1}{\sqrt\theta}
 \le Y_w:=\left(2\int_{J_w}|q'-p'|^2\right)^{1/2}.
\]
Indeed the relative chord between the bracketing hits stays in the unit
ball. The interpolation error between times $a'\le t\le z'$ is the
integral of $q'-p'$ against
$\mathbf1_{[a',t]}-\frac{t-a'}{z'-a'}\mathbf1_{[a',z']}$.
Its scalar kernel has squared norm $(t-a')(z'-t)/(z'-a')\le\theta$.
Passing to relative coordinates costs a factor of $\sqrt2$.
Each time lies in at most $2w+2$ possible windows, so
$\E Y_w^2\le Cw E_0/M$.

For $j=h,b$ take $w_j=2N2^{-j}$. Both windows fit in $[a,z]$ for
large $n$. Locate the depth-$j$ block containing the next hit after the
slot. Its two neighbors lie on opposite sides of the slot within $J_{w_j}$.
Let $Z_j$ be the sum over those neighbors of their numbers of missing
members of $F(I)$. Each neighbor is used at most $2N2^{-j}$ times.
There are at least $M/40\ge N/4000$ possible slots. Thus
\[
 \E Z_j\le8000\delta_j(I),\qquad \E Y_{w_j}^2\le C2^{-j}E_0 .
\]
Markov's inequality gives positive probability of all four events
\[
 Z_h=0,\quad Z_b\le(\log n)^3,\quad
 Y_{w_h}\le(\log n)^{-20}\sqrt{E_0},\quad Y_{w_b}\le n^{-50}\sqrt{E_0}.
\]
Indeed the sum of failure probabilities is at most
$8000\kappa+8000/\log n+C((\log n)^{-40}+n^{-100})$.
Every pair is then bracketed in the larger window, and all but at most
$(\log n)^3$ are bracketed in the smaller. Divide \eqref{actionineq} by
$|W|\sqrt{\theta E_0}$ and use the supposed bound on each $\lambda_e$.
This gives
\[
 1<(\log n)^6\big((\log n)^3(\log n)^{-20}+m n^{-50}\big),
\]
which is impossible since $m\le n^2/2$.
\end{proof}

\section{Cuts and equations for the velocity change}\label{equations}

To contradict Lemma~\ref{action}, we will choose the endpoints of a
segment in two separated descendants of a common node $I$. In
Section~\ref{sampling} we choose descendants of small impulse and short
duration. For any pair present in both, a nearby hit in each descendant
then makes $h_e$ small at both endpoints. Each common pair supplies one
equation for the velocity change. We first bound each individual impulse
using cuts of the reference configuration.

\subsection{A family of cuts independent of the dimension}

Let $Q_i$ project in $\R^d$ onto the span of the directions $u_e$ for
$e\in E$ incident to $i$. For a standard Gaussian vector $g\in\R^d$,
order the centers by decreasing $g\cdot x_i$, resolving ties by label.
For each prefix take the vector $f$ with $f_i=Q_i g$ on that prefix
and $f_i=0$ elsewhere. Denote the list by $\cF(g)$. For any linear map
$D$ on the configuration space, or on a space containing it, write
\[
 \cuts(D)=\E_g\max_{f\in\cF(g)}|Df|.
\]
Vectors are extended by zeros whenever needed.
For each $e$ all $f\cdot a_e$ are nonnegative and their maximum is
$|g\cdot u_e|$. Indeed $Q_i$ preserves the direction of every incident
pair. Also
\begin{equation}\label{cutnorm}
 \E_g\max_{f\in\cF(g)}|f|^2=\sum_i\rank Q_i\le2m .
\end{equation}
Write $W_K=\sum_e\lambda_e(K)a_e+O(T S_K)$, using the Euclidean norm
for a vector error. View $W_K^\top$ as the linear functional
$f\mapsto W_K\cdot f$. Maximizing for one $e$ at a time and taking
expectations gives
\begin{equation}\label{cut}
 \sqrt{2/\pi}\,\lambda_e(K)
 \le \cuts(W_K^\top)+CT\sqrt m\,S_K .
\end{equation}
The quantity on the right is the same for every pair.

\subsection{Accounting for the flights}

For a nonempty block $I$ with $F=F(I)$ let
\[
 d_e(I)=|v_e(\inf I)|^2,\qquad
 V_I=\max_{t\in I,\,e\in F}|v_e(t)|^2 .
\]
Include the velocities on both sides of each hit. On flights $h_e$ has
derivative $|v_e|^2$, which differs from $d_e(I)$ by at most $8S_I$.
At any hit the jump in $h_e$ differs from the pairing of $a_e$ with the
jump in $v$ by at most $CT$ times the impulse. Thus for regular $s<t$
in $I$ and $W=v(t)-v(s)$,
\begin{equation}\label{slopes}
 h_e(t)-h_e(s)=a_e\cdot W+(t-s)d_e(I)+O(T S_I)
 \qquad(e\in F).
\end{equation}
The impulse itself can be arbitrarily small. We therefore keep $t-s$
as an unknown even on this short interval.

Put $\mathcal B=(\R^d)^n\oplus\R^E$ and let $\eta_e$ denote the unit vector
of the extra coordinate for $e$. Define
\[
 \eps=n^{-20},\qquad c_I=(n^{500}S_I+n^{-20}V_I)^{-1}.
\]
Then $c_J\ge c_I$ on every nonempty subblock $J$ of $I$. Use the two
lists of rows
\[
 r_e=(a_e,\eps \eta_e)\in\mathcal B,\qquad
 \wt r_{I,e}=(r_e,c_I d_e(I))\in\mathcal B\oplus\R .
\]
For either list, every sublist has least singular value at least $\eps$,
by the extra coordinates. Its operator norm is at most $n^{22}$ since
$c_I d_e(I)\le n^{20}$ and $\sqrt m\le n$.

Write $P_V$ for orthogonal projection onto $V$. For $H\subseteq F$ let
$U_H$ and $\wt U_{I,H}$ be the spans of the two lists on $H$, respectively.
An empty list has span zero.

\subsection{When equations disappear}

For a transition $I\to J$ to a nonempty subblock with $F(J)=H$ define
\[
 L_{I,H}=U_F\cap U_H^\perp,\qquad
 \wt L_{I,H}=\wt U_{I,F}\cap\wt U_{I,H}^\perp .
\]
These spaces describe the equations lost on restricting to $H$. Both
use the data of $I$. The first row list gives nested spans along a chain
of blocks. In the second list even a retained row can change its last
coordinate. We address this by considering projections only on inputs
from $\mathcal B$.

Let $M_I^0=P_{U_F}$ and $D_{I,H}^0=P_{L_{I,H}}$. Let $M_I^1$ and
$D_{I,H}^1$ be the compressions to $\mathcal B$ of $P_{\wt U_{I,F}}$
and $P_{\wt L_{I,H}}$. Compression takes an input in $\mathcal B$ and
drops the last coordinate of the output.

\begin{lemma}\label{compression}
For $a=0,1$, in the order of symmetric matrices,
\begin{equation}\label{psd}
 0\preceq D_{I,H}^a\preceq M_I^a-M_J^a+n^{-400}\Id .
\end{equation}
\end{lemma}
\begin{proof}
For $a=0$ this is equality without the error. For $a=1$ take any unit
vector in $\wt U_{J,H}$ and express it as $\sum_{e\in H}\alpha_e\wt r_{J,e}$.
Then $|\alpha|\le n^{20}$. Replace the rows by $\wt r_{I,e}$. The first
coordinates stay fixed, and the last coordinate is multiplied by
$c_I/c_J\le1$ up to an error of at most
\[
 c_I|\alpha|\left(\sum_{e\in H}|d_e(I)-d_e(J)|^2\right)^{1/2}
 \le8n^{20}\sqrt m\,c_I S_I\le n^{-478}.
\]
Consequently the new vector has norm at most $1+n^{-478}$ and pairs
exactly as before with every $f\in\mathcal B$. Taking suprema gives
\[
 |P_{\wt U_{J,H}} f|\le(1+n^{-478})|P_{\wt U_{I,H}} f|.
\]
Square and use the orthogonal decomposition
$\wt U_{I,F}=\wt U_{I,H}\oplus\wt L_{I,H}$ to obtain \eqref{psd}.
\end{proof}

\section{Comparing two sets of equations}\label{angles}

Suppose two descendants retain sets $H_1,H_2$ of pairs. We will need
bounds for the loss on restricting to $H_1\cap H_2$. The sum of the two
lost spaces can be poorly conditioned. We show how a random subset of
pairs can be used to select the second descendant so that this sum is
controlled.

For either row list of a fixed parent, write $V$ for its full span on
$F$, $V_H$ for its span on $H$, and $L_H=V\cap V_H^\perp$. For
$A\subseteq E$ set
\[
 B_V(A)=\spn\{P_V \eta_e:e\in A\}.
\]
The pairing of row $e$ with $P_V \eta_g$ is $\eps$ for $g=e$ and zero
otherwise. By independence and dimension,
\begin{equation}\label{dual}
 L_H=B_V(F\setminus H).
\end{equation}

\begin{lemma}\label{angle}
Let $G_i=F\setminus H_i$. If $G_2\subseteq G_1\cup A$ and
$\tr(P_{L_{H_1}}P_{B_V(A)})\le1/4$, then for every $w$,
\[
 |P_{L_{H_1\cap H_2}}w|\le
 2\big(|P_{L_{H_1}}w|+|P_{L_{H_2}}w|\big).
\]
\end{lemma}
\begin{proof}
By \eqref{dual} a unit vector in $L_{H_1\cap H_2}$ is a sum of vectors
$v_1\in L_{H_1}$ and
$v_2\in B_V(G_2\setminus G_1)\subseteq B_V(A)\cap L_{H_2}$.
The trace is the squared Frobenius norm of the product of the projections.
Hence $|v_1\cdot v_2|\le|v_1||v_2|/2$ and
$|v_1|^2+|v_2|^2\le2$. Pair with $w$ and take a supremum.
\end{proof}

For a fixed $A\subseteq E$ let $T_A(I,H)$ be the sum of the two traces,
one for each list. Thus, with $F=F(I)$,
\[
 T_A(I,H)=\tr(P_{L_{I,H}}P_{B_{U_F}(A)})
       +\tr(P_{\wt L_{I,H}}P_{B_{\wt U_{I,F}}(A)}).
\]

\begin{lemma}\label{overlap}
On any finite nested chain of nonempty blocks,
$\sum_{I\to J} T_A(I,F(J))\le C|A|\log n$.
\end{lemma}
\begin{proof}
Transitions with unchanged pair set have zero cost. Compress each run
of such transitions to one step, leaving all strict losses unchanged.
There are then at most $2m+1$ steps.

Fix $A\ne\varnothing$ and a choice $a$ of row list. Let $B$ have columns
$\eta_g$, $g\in A$, in $\mathcal B$, and put
\[
 G_I=B^\top M_I^a B,\qquad K=B^\top D_{I,H}^a B,\qquad
 \overline G_I=G_I+n^{-140}\Id .
\]
The matrix $G_I$ is the Gram matrix of $P_V \eta_g$, $g\in A$.
Columns for $g\notin F$ vanish. On the other indices the least eigenvalue
is at least $n^{-84}$. Indeed, pairing $P_V Bu$ with the rows for a
coefficient vector $u$ supported there gives a vector of norm $\eps|u|$.
The row norm bound implies $|P_V Bu|\ge n^{-42}|u|$.

Let $G_I^\dagger$ invert $G_I$ on its range and vanish on its kernel.
The projection formula for the column space of $P_V B$ gives
$\tr(P_{L_H}P_{B_V(A)})=\tr(G_I^\dagger K)$. Since $K$ is positive
semidefinite, the spectral bound makes this at most
$2\tr(\overline G_I^{-1}K)$. By \eqref{psd},
\begin{align*}
 \tr(\overline G_I^{-1}K)
 &\le\tr\big(\overline G_I^{-1}(\overline G_I-\overline G_J)\big)
      +|A|n^{-260}\\
 &\le\log\det\overline G_I-\log\det\overline G_J+|A|n^{-260}.
\end{align*}
The second inequality uses $1-u\le-\log u$ on the eigenvalues of
$\overline G_I^{-1/2}\overline G_J\overline G_I^{-1/2}$.
The determinants telescope, with all eigenvalues of $\overline G$
between $n^{-140}$ and two. The sum for both lists is at most
$C|A|\log n$, as required.
\end{proof}

\subsection{Summing the projections of cuts}

Use the same cost for the two row lists. Put
\[
 B(I,H)=\cuts(P_{L_{I,H}})+\cuts(P_{\wt L_{I,H}}).
\]
\begin{lemma}\label{chain}
Along every finite nested chain of nonempty blocks,
$\sum_{I\to J} B(I,F(J))^2\le C m\log^2(2n)$.
\end{lemma}
\begin{proof}
Compress runs with unchanged pair set as in Lemma~\ref{overlap}.
Let $P_i$ denote the successive projections onto the lost spaces for
either one of the lists. By summing \eqref{psd} over at most $2m+1$
steps we obtain $\sum_i|P_i w|^2\le2|w|^2$ for $w\in\mathcal B$.

We use the dyadic argument of the Rademacher--Menshov inequality
(cf.\ \cite[Proposition~2.1]{RM} for the orthogonal case).
Fix $g$ and pad the order by zeros to the next power of two. Each prefix
is the union of at most $r=1+\lceil\log_2 n\rceil$ disjoint dyadic
intervals. Write $f_D$ for the vector supported on a dyadic interval $D$
with entries $Q_jg$ there. By Cauchy--Schwarz,
\[
 \sum_i\max_{f\in\cF(g)}|P_i f|^2
 \le r\sum_D\sum_i|P_i f_D|^2
 \le 2r\sum_D|f_D|^2=2r^2\sum_j |Q_jg|^2 .
\]
Take expectations and apply Jensen's inequality and \eqref{cutnorm}.
Adding the bounds for both lists proves the claim.
\end{proof}

\section{Choosing two portions of the collision list}\label{sampling}

Consider a block of $2^D$ hits. Let $X$ be a uniformly chosen hit and
$I_i$ its node at depth $i$ in the bisection tree, starting with $i=0$.
Write $F_i=F(I_i)$. The successive left and right choices of $X$ are
$D$ independent fair bits.

Divide the first $2b\lfloor D/(2b)\rfloor$ bisections into batches of
$2b$ each. In a batch starting at $a$ use the depths $a\le i<a+b$.
For every such depth we take the same bottom block $J=I_{a+2b}$,
with pair set $H=F(J)$. Thus $J$ lies at least $b$ levels below each
node used in the batch. Independently of $X$ form $A$ by including each
pair in $E$ independently with probability $\rho=(\log n)^{-5}$.
For this batch reveal the set
\begin{equation}\label{reveal}
 Z=(F_a\setminus H)\cup A .
\end{equation}
Revealing the same set at many depths allows us to count the information
about disappearing pairs only once per batch.

\subsection{Information about the sample location}

For probability vectors the divergence of Section~\ref{stability} becomes
$\KL(p\Vert q)=\sum_j p_j\log(p_j/q_j)$, with zero terms omitted.
This relative entropy is nonnegative by Jensen's inequality.
Mutual information is the mean relative entropy of the
conditional law from the marginal law. At a node $I$ of a used depth $i$
let $\mathcal I(I)$ be the mutual information between $Z$ and the next
three bits of $X$ under the law conditioned on $I_i=I$. Those bits
specify an eighth of $I$.

\begin{lemma}\label{info}
Over the used depths of all batches,
$\sum_i \E\mathcal I(I_i)\le 3m\log(1/\rho)$.
\end{lemma}
\begin{proof}
Condition on the top node of one batch. Given $X$, the law of $Z$ is
that of $A$ conditioned to contain $F_a\setminus H$. Its relative
entropy from the original law of $A$ is $|F_a\setminus H|\log(1/\rho)$.
Averaging bounds the mutual information of $Z$ and $X$ from above.
Indeed splitting the logarithm of the probability ratio gives this
mutual information plus the nonnegative relative entropy of the marginal
law of $Z$ from the reference law.

By the chain rule for mutual information \cite[Theorem~2.5(4)]{PW},
the information about $X$ is the sum of the information about its bits
conditional on preceding bits. Indeed factor the probabilities of a
bit string, with and without conditioning on $Z$, into products of
the successive conditional probabilities. The mean logarithm of their
ratio is the sum of the conditional mutual informations. After averaging over the preceding bits,
each three-bit term uses three of these nonnegative summands. Each bit
occurs at most three times. Sum over the batches and use that on each
branch each pair disappears at most once.
\end{proof}

\begin{lemma}\label{pick}
If $D>2b+C_*m\ell(n)$ for a sufficiently large absolute $C_*$,
some node $I$ at a used depth $i$ satisfies
\begin{align}
 \delta_h(I)&\le\kappa,\qquad \delta_b(I)\le(\log n)^2,\qquad
             \mathcal I(I)\le\kappa,\label{typical}\\
 \Prob\big(B(I,H)&>(\log n)^4\mid I_i=I\big)\le\kappa,\qquad
 \E\big(T_A(I,H)\mid I_i=I\big)\le\kappa .\label{costs}
\end{align}
\end{lemma}
\begin{proof}
For $j=h,b$, $\sum_i \E\delta_j(I_i)\le jm$, since each disappearance
on a branch is counted at most $j$ times. Lemma~\ref{info} controls the
third term.

For each of the $b$ possible offsets $i-a$, the transitions
$I_i\to I_{a+2b}$ in successive batches on a branch are part of one
nested chain. Insert the intervening restrictions and use nonnegativity.
Lemmas~\ref{chain} and~\ref{overlap} give
\[
 \sum_i\E B(I_i,H)^2\le Cbm\log^2(2n),\qquad
 \sum_i\E T_A(I_i,H)\le Cbm\rho\log n .
\]
Here $H$ is the bottom set in the current batch and we used
$\E|A|=m\rho$. By Markov's
inequality the expected number of used depths failing a test is at most
\[
 \frac{hm}{\kappa}+\frac{bm}{(\log n)^2}
 +\frac{3m\log(1/\rho)}{\kappa}
 +\frac{Cbm\log^2(2n)}{\kappa(\log n)^8}
 +\frac{Cbm\rho\log n}{\kappa}
 \le C m\ell(n).
\]
There are at least $D/2-b$ used depths, proving the assertion.
\end{proof}

\subsection{Separated samples}

Assume the depth hypothesis of Lemma~\ref{pick}. Fix its node $I$ and
condition throughout on $I_i=I$. Put $F=F(I)$, $S=S_I$ and let $N$ be
its number of hits. The bottom block $J=I_{a+2b}$ lies at least $b$
levels below $I$, so $N\ge2^b$. Let $I_c$ be the middle half of $I$ in
hit order and $T_c$ its duration. By \eqref{typical} and Lemma~\ref{action},
every $e\in F$ hits before and after $I_c$. This implies
\begin{equation}\label{small}
 T_c V_I\le 5S .
\end{equation}
Indeed, between the outgoing side of the earlier hit and the incoming
side of the later one, $h_e$ goes from positive to negative. Its own
hits increase it, and each other hit changes it by at most twice the
impulse since $|q_e|\le1+4T$ and at most one ball is shared. Thus
$\int_{I_c}|v_e|^2\le2S$. Relative velocities vary by at most $2S$
throughout $I$, so $T_c\sup_I |v_e|^2\le4S+8T_c S^2\le5S$.

Call a bottom block inside $I_c$ light if its impulse and duration
are at most $n^{-80}S$ and $n^{-80}T_c$, respectively. The probability
that $X$ lies in $I_c$ and its block is not light is at most
$2n^{80}2^{-b}$. There are at least $2^b$ equally likely bottom blocks
in $I$ and the two tests exclude at most $2n^{80}$ of those in $I_c$.
At every regular time in a light block $J$,
\begin{equation}\label{light}
 |h_e|\le n^{-79}S\qquad(e\in F(J)).
\end{equation}
Compare with a hit on $e$ in $J$, where $|h_e|\le S_J$ on either side.
Jumps change $h_e$ by at most $3S_J$ in total variation and
\eqref{small} controls its flight increase.

First sample $X,A,Z$ by \eqref{reveal}. Given $Z$, draw $X'$ from the
conditional law of $X$ given $Z$, independently of $(X,A)$ under this
conditioning. The marginal of $X'$ is uniform in $I$. Write $J_1,J_2$
for the bottom blocks of $X,X'$ and $H_1,H_2$ for their pair sets.
We always have
\begin{equation}\label{cover}
 F\setminus H_2\subseteq (F\setminus H_1)\cup A .
\end{equation}
Indeed $F_a$ is fixed by $I$, and $F_a\setminus H_2\subseteq Z$
by the support of the conditional law. Intersect with $F$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.34cm,y=1cm,font=\small]
 \fill[ink!5] (2,0) rectangle (6,.54);
 \fill[sea!17] (2,0) rectangle (3,.54);
 \fill[sea!17] (5,0) rectangle (6,.54);
 \draw[ink] (0,0) rectangle (8,.54);
 \foreach \i in {1,...,7}{\draw[ink] (\i,0)--(\i,.54);}
 \foreach \i in {1,...,8}{\node[ink] at (\i-.5,.27) {\i};}
 \draw[ink,thin] (2,.72)--(2,.84)--(6,.84)--(6,.72);
 \node[above,ink] at (4,.84) {middle half $I_c$};
 \foreach \x/\j/\lab in {2.24/1/s,5.76/2/t}{
  \draw[sea,very thick] (\x,0)--(\x,.54);
  \draw[sea] (\x,0)--(\x,-.19);
  \node[below,sea] at (\x,-.19) {$\lab\in J_{\j}$};
 }
 \draw[<->,rust] (3,-.29)--(5,-.29);
 \node[below,rust] at (4,-.34) {$N/4$ hits};
\end{tikzpicture}
\caption{The eight equal portions of $I$ in hit order. A sample in the
third eighth and another in the sixth leave at least two whole eighths
between their bottom blocks. Elapsed times can differ across eighths.}
\label{fig:samples}
\end{figure}

Let $p_l(Z)$ be the conditional probability that $X$ lies in the $l$th
eighth, indexed from one, and let $u$ be uniform on the eight indices.
Since $x\log x$ has second derivative at least one on $(0,1]$,
\[
 \E\sum_{l=1}^8(p_l(Z)-1/8)^2
 \le 2\E\,\KL(p(Z)\Vert u)=2\mathcal I(I)\le 2\kappa .
\]
The estimate extends to zero by continuity. Conditional independence,
the uniform marginals and Cauchy--Schwarz give
\[
 \Prob(X\text{ in third eighth},\ X'\text{ in sixth eighth})
 =\E[p_3(Z)p_6(Z)]\ge1/64-2\kappa .
\]

The trace test uses only the original pair $(X,A)$ and is made before
conditioning on any separation event. By \eqref{costs},
$\E T_A(I,H_1)\le\kappa$. No independence of $A$ and
$X'$ is required. The probability that the trace sum exceeds $1/4$
is at most $4\kappa$. By the two uniform marginals and \eqref{costs},
the probability that either $B(I,H_j)$ exceeds $(\log n)^4$ is at most
$2\kappa$. Subtracting these probabilities and the two possible failures
of lightness in $I_c$ from the separation probability leaves a positive
number. Fix a choice passing all the tests in the indicated eighths.

Set $H_*=H_1\cap H_2$. Apply Lemma~\ref{angle} to each list
using \eqref{cover}. Maximize over cuts and take expectations. Then
\begin{equation}\label{both}
 B(I,H_*)\le 2\big(B(I,H_1)+B(I,H_2)\big)\le4(\log n)^4 .
\end{equation}

\section{Recovering the velocity change}\label{recover}

Choose regular times $s\in J_1$ and $t\in J_2$. Write
$\Delta=t-s$, $W=v(t)-v(s)$, $U=|W|$ and $S_*=S_{[s,t]}$.
There are at least $N/4\ge2r_I$ hits between the samples
(Figure~\ref{fig:samples}). By Lemma~\ref{basic},
\begin{equation}\label{comp}
 S/(100R^2)\le S_*\le RU,\qquad S\le100R^3 U .
\end{equation}
Thus all errors can be estimated relative to the net change $U>0$,
even when that change is very small.

In $\mathcal B$ put $w=(W,0)$, and in $\mathcal B\oplus\R$ put
$z=(w,\Delta/c_I)$. From \eqref{small} and $\Delta\le\min(T,T_c)$,
\begin{equation}\label{time}
 0\le\Delta/c_I\le(n^{500}T+5n^{-20})S\le n^{-13}U .
\end{equation}
In particular $|z|\le2U$. For $e\in H_*$, by \eqref{slopes} and
\eqref{light},
\[
 \xi_e:=\wt r_{I,e}\cdot z,\qquad
 |(\xi_e)_{e\in H_*}|\le3\sqrt m\, n^{-79} S
 \le n^{-50}\eps U .
\]
Here we used \eqref{comp} and $\sqrt m\le n$. Also, by \eqref{law},
\begin{equation}\label{positive}
 \left|w-\sum_{e\in F}\lambda_e([s,t])r_e\right|
 \le(\eps+CT)S_*\le n^{-17}U .
\end{equation}

We compare the two projections of the \emph{same cut}. For brevity write
$H=H_*$, $L=L_{I,H}$, $\wt L=\wt L_{I,H}$. Given a cut $f$, put
\[
 p=P_{U_F}f,\qquad (q_*,\tau)=P_{\wt U_{I,F}}(f,0),\qquad u=p-q_* .
\]
Both $p$ and $q_*$ belong to $U_F$. By orthogonality of projection errors,
\begin{equation}\label{difference}
 r_e\cdot u=\tau c_I d_e(I)\qquad(e\in F).
\end{equation}
Thus all pairings on the left have the same weak sign. Moreover,
\begin{equation}\label{loss}
 |P_L u|\le |P_L f|+|P_{\wt L} f|,
\end{equation}
since the first coordinates of every vector in $\wt U_{I,H}$ lie in $U_H$.

To see the role of signs, put $u_+=\operatorname{sgn}(\tau)u$.
If $\tau=0$, then $u=0$ by \eqref{difference}. Otherwise the nonnegative
coefficients in \eqref{positive} give
$w\cdot u_+\ge -n^{-17}U|u|$. In the other direction write
$P_{U_H}u_+=\sum_{e\in H}\gamma_e r_e$, so
$|\gamma|\le |u|/\eps$. Pair this expansion with $u_+$. By
\eqref{difference},
\[
 |\tau|c_I\sum_{e\in H}\gamma_e d_e(I)=|P_{U_H}u_+|^2\ge0 .
\]
Thus the sum is nonnegative even though the $\gamma_e$ may have either
sign. Since $\Delta\ge0$,
\[
 w\cdot P_{U_H}u_+=\sum_{e\in H}\gamma_e\xi_e
            -\Delta\sum_{e\in H}\gamma_e d_e(I)\le n^{-50}U|u|.
\]
As $|u|\le2|f|$, \eqref{loss} gives in both cases
\[
 |w\cdot u|\le U\big(|P_L f|+|P_{\wt L} f|+2n^{-17}|f|\big).
\]

Finally $w\cdot p$ differs from $w\cdot f$ by at most $n^{-17}U|f|$
by \eqref{positive}. To bound $w\cdot q_*$, the least singular value
estimate gives $|P_{\wt U_{I,H}}z|\le n^{-50}U$. Hence
\[
 |w\cdot q_*|\le |z\cdot(q_*,\tau)|+|\tau|\Delta/c_I
 \le 2U|P_{\wt L} f|+(n^{-50}+n^{-13})U|f|.
\]
Use $p=u+q_*$, take the maximum and average. By \eqref{both} and
\eqref{cutnorm}, $\cuts(W^\top)\le 15(\log n)^4U$.
Finally \eqref{cut} and $S_*\le RU$ imply
\[
 \max_e\lambda_e\le(\log n)^5 U .
\]
This contradicts Lemma~\ref{action} on the segment between $s$ and $t$.

\begin{proof}[Proof of \eqref{shpair}]
We have proved $D\le2b+C_*m\ell(n)$ for every block of $2^D$ hits.
A nonempty list has a consecutive block of power-of-two length at least
half the length of the list. This proves \eqref{shpair} and completes Proposition~\ref{short}.
\end{proof}

Two contributions of order $m\ell(n)$ occur in Lemma~\ref{pick}.
The action argument uses $h$ levels to absorb the power of $\log n$
in the impulse estimate. The information estimate costs
$\log(1/\rho)=5\log\log n$ for each missing pair. Both affect the question
of an exponential upper bound in a fixed dimension.

\section{A walk with prescribed contacts}\label{construct}

We prove the lower bounds in Theorems~\ref{main} and~\ref{pairs}.
The reflection argument of Burago and Ivanov \cite{BI} turns a sequence
of triples of contacts into a long history. Our task is to realize many
such triples on the same balls in a small dimension. We describe the
required geometry first and prove the reflection argument in
Section~\ref{last}.

A \emph{walk} is a list of vertices $w_0,\ldots,w_L$ with distinct
undirected edges $w_{j-1}w_j$. At every interior visit $w_j$, assign
one extra edge incident to $w_j$. All the extra edges are distinct from
one another and from the walk edges. Use the order
\[
 e_{2j-1}=w_{j-1}w_j\quad(1\le j\le L),\qquad
 e_{2j}=\text{edge assigned at }w_j\quad(1\le j<L).
\]
Figure~\ref{fig:walk} illustrates the ordering. An interior visit specifies a triple $e_{2j-1},e_{2j},e_{2j+1}$.
At any vertex take the two unit directions of incident edges pointing
away from the vertex. The required dot product is
\begin{equation}\label{req}
  -2\eps^{|i-j|}\ \text{if }e_i,e_j\text{ belong to a common triple},
  \qquad 0\ \text{otherwise}.
\end{equation}
The vertices of a packing have mutual distances at least one.
We will make the unit pairs precisely these $2L-1$ edges.
A vertex can occur many times. In particular, at the other end of
an assigned edge all its dot products with other incident edges are zero.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.43cm,y=1cm,font=\small,line cap=round]
 \draw[sea!13,line width=12pt] (2.15,0)--(3.85,0);
 \draw[sea!13,line width=12pt] (3,0)--(3,1);
 \foreach \i in {0,...,5}{
  \pgfmathtruncatemacro{\j}{2*\i+1}
  \draw[sea,very thick] (\i,0)--(\i+1,0) node[midway,below=3pt] {$e_{\j}$};
 }
 \foreach \i in {1,...,5}{
  \pgfmathtruncatemacro{\j}{2*\i}
  \draw[rust,very thick] (\i,0)--(\i,1) node[midway,right=2pt] {$e_{\j}$};
  \fill[rust] (\i,1) circle (2.2pt);
 }
 \foreach \i in {0,...,6}{\fill[ink] (\i,0) circle (2.6pt);}
 \node[above,ink] at (3,1.23) {visit to $w_3$};
 \node[below left,ink] at (0,0) {$w_0$};
 \node[below right,ink] at (6,0) {$w_6$};
\end{tikzpicture}
\caption{The first six steps, drawn in visit order. Odd labels follow
the walk. Each even label is an assigned edge. The triple at $w_3$
consists of $e_5,e_6,e_7$. Distinct positions in the drawing can
represent the same ball.}
\label{fig:walk}
\end{figure}

\begin{lemma}[Reflection construction]\label{ref}
Suppose $L\ge2$ and these packings exist for all sufficiently small
$\eps>0$. There is a finite hard-ball history in the same dimension,
using the listed pairs, with at least $2^L$ hits on the last pair.
\end{lemma}

The argument is recalled in Section~\ref{last}. We first give the
geometric construction. Put
\[
             a=2\binom{15}{7},\qquad N=a^k .
\]

\begin{proposition}\label{parameters}
There are absolute constants $C_1,C_2$ such that for every $k\ge2$
and $b\ge1$ we can realize \eqref{req} for a walk of length $L$ with
$bkN\le L\le C_1bkN$, using at most $C_1 bN$ vertices in dimension
at most $C_2 k$.
The smallness required of $\eps$ may depend on $b,k$.
\end{proposition}

\begin{proof}[Deduction of the lower bounds]
Take $C_1,C_2\ge1$. Put
\[
 k=\left\lfloor\min\left\{\frac d{C_2},
          \frac{\log(n/C_1)}{\log a}\right\}\right\rfloor,\qquad
 b=\left\lfloor \frac n{C_1a^k}\right\rfloor .
\]
For sufficiently large $n,d$, $k\ge2$, $k\ge c_0\min\{d,\log n\}$
and $bN\ge n/(2C_1)$. Apply Proposition~\ref{parameters}
and Lemma~\ref{ref}. Embed the result in $\R^d$ and put any unused
balls at rest far from the finite history. This proves \eqref{low}.
Only the $2L-1$ listed pairs can collide, so
$m\le 2C_1bkN\le2nk$. This gives the pair count in Theorem~\ref{pairs}.
\end{proof}

\section{A packing for two letters}\label{pair}

We use a finite alphabet $\A$ with $a$ letters. A letter is a subset
of $\{1,\ldots,15\}$ of size seven or eight. Its type $\pi(x)$ is
zero or one respectively. In the graph $G$ on these letters, an edge
means inclusion of the smaller set in the larger. The graph is
bipartite and 8-regular. It has no four-cycle since two distinct
seven-sets have at most one common eight-set containing them.

Split the edges into eight perfect matchings by repeated deletion.
Indeed in a regular bipartite graph of positive degree any set of
vertices on one side has at least as many neighbors, by counting
edges. A maximum matching leaving a vertex on that side unmatched
would violate this inequality. Starting there and following alternating
paths, each reachable vertex on the other side must be matched or
we could augment. Its mate is reachable too, so the reachable set on
the first side has more vertices than neighbors. Pair the matchings to form four spanning unions
of cycles and orient the cycles. Call the resulting directed graphs
$P_0,Q_0,P_1,Q_1$. Thus each letter has one incoming and one outgoing
edge in each graph. Their underlying undirected edges are disjoint.
Write $G_t=P_t\cup Q_t$, ignoring orientation when stating
distance conditions.

\subsection{One letter}

We first need a positive definite Gram matrix $B$ for points at
squared distance one on $G$, two at graph distance two, and greater
than one on every other distinct pair. Write $\chi_x$ for the indicator
of $x$ and $u_x$ for a different coordinate unit vector for each $x$.
Take the Gram matrix of
\[
       \frac14\left(\sqrt{15}\left(\chi_x-\frac{|x|}{15}\ind\right),u_x\right).
\]
The last components imply positive definiteness. For $x\ne x'$ the
squared distance is
\[
      \frac{15|\chi_x-\chi_{x'}|^2-(|x|-|x'|)^2+2}{16}.
\]
This gives the specified distances. Moreover, any subgraph of $G$
can be used in place of $G$. Increase the squared distance of each
discarded edge by a sufficiently small amount, leaving the others
unchanged. With fixed diagonal this changes just the corresponding
off-diagonal entries, and the matrix stays positive definite.
All such assertions concern a fixed finite alphabet.

\subsection{Two letters}

On pairs $(x,y)$ use all the vertical edges changing $y$ along $G$.
For type $t$ choose a subgraph $H_t\subset G_t$. At a fixed $y$
use exactly the horizontal edges changing $x$ along $H_{\pi(y)}$.
Thus a vertical step switches between disjoint sets of allowed
horizontal edges.

\begin{lemma}\label{two}
This graph has a packing with a positive definite Gram matrix.
Every angle between incident edges is right. All edges have length
one, and all nonedges between distinct vertices have length strictly
greater than one. The dot products at the angles can be prescribed
independently in a neighborhood of zero while keeping these length
and clearance conditions.
\end{lemma}

\begin{proof}
The graph is bipartite by the sum of the types modulo two.
A four-cycle in a single letter is impossible. A four-cycle using
both letters would require the same horizontal edge at opposite
types of $y$. Thus there is no four-cycle. Two edges incident to
one vertex determine a pair of nonadjacent outer vertices with
that vertex as their unique common neighbor.

For $t=0,1$ choose symmetric matrices $A_t$ on $\A$ with zero diagonal.
Set $(A_t)_{xx'}=0$ if $x\ne x'$ have distance one or two in $H_t$.
No pair requires zero for both matrices. Indeed an edge and a
two-step path have different endpoint types relative to one another,
and two different two-step paths would form a four-cycle in $G$.
Assign $-1$ to the other entry when one zero is required, and
$-1/2$ to both entries when neither is required. Thus
\[
                  A_0+A_1=I-\ind\ind^\top .
\]

Start with $K^0_{xy,x'y'}=B_{xx'}+B_{yy'}$. It is positive
semidefinite, with kernel consisting of arrays whose row and column
sums vanish. Define a symmetric perturbation $R$ by
\begin{align}
 R_{xy,x'y'}={}&\ind_{\pi(y)=\pi(y')}(A_{\pi(y)})_{xx'}\nonumber\\
 &+\tfrac14\left(
 \ind_{x=x',\,y=y'}-\ind_{\pi(y)=\pi(y'),\,x=x'}
       +\ind_{\pi(y)=\pi(y'),\,y\ne y'}\right).               \label{pert}
\end{align}
For $c\in\ker K^0$ put $s_t(x)=\sum_{y:\pi(y)=t} c_{xy}$.
Then $s_1=-s_0$ and $\sum_x s_0(x)=0$. The last indicator in
\eqref{pert} contributes zero, by the column sums of $c$. Therefore
\[
  c^\top Rc=|s_0|^2+\tfrac14\big(|c|^2-2|s_0|^2\big)
           =\tfrac14|c|^2+\tfrac12|s_0|^2.
\]
Consequently $K^0+\delta R$ is positive definite for sufficiently
small $\delta>0$. For example, unit vectors violating positivity
along a sequence $\delta\downarrow0$ would have a limit point in
$\ker K^0$ with nonpositive $R$-form.

The diagonal is unchanged. When $x=x'$ the perturbation vanishes.
When $y=y'$ it is just $A_{\pi(y)}$ on the horizontal slice.
Hence every discarded horizontal edge has gained strictly positive
squared length, and the required horizontal edges and two-step
distances are unchanged. A two-step path using both letters changes
the type of $y$, so its outer distance is unchanged as well.
Every other pair differing in both letters originally had squared
distance at least two. These inequalities give the packing and
the right angles.

Finally, for each angle with desired dot product $\alpha$ set the
outer squared distance to $2-2\alpha$. These prescriptions affect
distinct nonedges. Keep the diagonal of the Gram matrix fixed and
change the corresponding off-diagonal entries. Positive definiteness
and clearance persist for all sufficiently small changes.
\end{proof}

\section{One pass from every word}\label{core}

The first $N$ centers are indexed by all words $x=(x_1,\ldots,x_k)$
in $\A^k$. At coordinate $i$ take
\[
         t_i(x)=\pi(x_{i+1})\quad(i<k),\qquad t_k(x)=0.
\]
A primary move at $i$ follows the outgoing $P_{t_i(x)}$ edge in
that letter. For $2\le i\le k$ a secondary move follows the outgoing
$Q_{t_i(x)}$ edge. Each is a permutation of the words since the
controlling letter is unchanged. Every underlying edge carries
a unique orientation.

Start one pass from each word. A pass makes the $k$ primary moves
in the order $1,\ldots,k$. Just before move $i\ge2$, assign the
outgoing secondary edge at $i$ to that visit. At each stage the
current words run through $\A^k$ once. Thus all these moves and
assignments are distinct as undirected edges, and they exhaust the
primary and secondary edges. The terminal word $T(x)$ is a
permutation of the starting words.

\begin{lemma}\label{words}
The $N$ words can be placed in dimension at most $C k$, with
unit distances precisely on the primary and secondary edges.
All the dot products \eqref{req} within the passes hold.
The other incidences among these edges have zero dot product.
Words differing in just one letter have distance bounded by an
absolute constant. The placement can be chosen continuously at
$\eps=0$.
\end{lemma}

\begin{proof}
Use the orthogonal sum of the following $k+1$ placements, and
multiply by $1/\sqrt2$.
\begin{enumerate}
\item Use the single letter $x_1$ with graph $G$.
\item For each $1\le i<k$, use $(x_i,x_{i+1})$ from Lemma~\ref{two}.
For $i=1$ take $H_t=P_t$. For $i>1$ take $H_t=G_t$.
\item Use the single letter $x_k$ with graph $G_0$.
\end{enumerate}
Each letter occurs twice. A pair differing in one letter therefore
has distance at least one, with equality exactly for an allowed move.
A pair differing in two or more letters differs in at least three
summands, so its squared distance is at least $3/2$. A one-letter
change has bounded length because the summands come from a fixed
finite list.

In the summand $(x_i,x_{i+1})$ make the following prescriptions
at every vertex. Directions at the vertex always point away from
that vertex, regardless of the orientation of the move.
\begin{enumerate}
\item Between an incoming horizontal primary edge and an outgoing
vertical primary edge prescribe $-4\eps^2$. Between the same
horizontal edge and an outgoing vertical secondary edge prescribe
$-4\eps$.
\item For each $t=0,1$, between the two outgoing vertical edges
of $P_t,Q_t$ prescribe $-4\eps$.
\item Set every other dot product between distinct incident edges
in this summand to zero.
\end{enumerate}
The prescription includes both possible types for the vertical
moves. In the full configuration only the type selected by the
next letter, or by $t_k=0$, is present. In particular there is
only one outgoing vertical primary and one outgoing vertical
secondary move at the relevant coordinate.

The two consecutive moves of a pass share exactly this summand.
Two moves at the same coordinate share two summands, but the
only nonzero prescription at that coordinate is in the summand
where it is vertical. Single-letter summands have right angles.
The factor $1/\sqrt2$ therefore gives exactly \eqref{req}.
Moves at coordinates differing by at least two have disjoint
summands. Since every prefix of a pass acts by a permutation,
the incoming primary move at $i$ and the outgoing moves at $i+1$
at any given word occur together in one of our triples.
This checks that no extra nonzero incidence was introduced.
The dimensions of the summands are bounded by $a^2$. Continuous
placements follow by taking positive square roots of the Gram matrices.
\end{proof}

\section{Joining the passes}\label{join}

We will add boundedly many vertices per word. We give details of
the joins because the number of copies $b$ can be arbitrarily
large compared with the dimension.

\subsection{The order of the passes}

Place $b$ copies of Lemma~\ref{words} in parallel layers at heights
$4j$, $0\le j<b$, adding one dimension. In each layer order all
the words so that consecutive ones differ in a single letter.
Such a list is obtained inductively by prefixing each possible
first letter to the shorter list, reversing the shorter list every
second time. Reverse the full list in every second layer so that
the last word of one layer and the first of the next agree.
Join consecutive members of this combined list by directed links.

On the same vertices add a directed arc for each pass, from its
initial to its terminal word in its layer. The arcs add one incoming
and one outgoing edge at every vertex. The links form a spanning directed
path and the arcs form disjoint directed cycles since the terminal
words are a permutation of the initial words. Follow the path,
traversing each cycle in full at its first vertex on the path.
This gives a trail using every arc and every link exactly once.
Whenever two passes are consecutive in the trail, insert a link
from their common vertex to itself. Now no two passes are consecutive.

Replace each arc by its pass. Each link will be replaced by a path
of $r$ unit steps, with the same absolute integer $r$ for all links,
and fresh internal vertices. Its endpoints have distance at most
an absolute $D\ge4$, by Lemma~\ref{words}. The ends of a loop are
the same vertex. There are at most $2bN$ links and only boundedly
many link ends at each word. Indeed there are at most two ends
from the original path and at most one inserted loop at a word.
A link within a layer has that layer as its index. A link between
two layers has the lower index. At most $3N$ links have any given
index. At interior visits of the resulting walk outside the
interiors of the passes, assign a fresh leaf edge. There are
$O(rbN)$ such visits. In particular many visits to a word inside
different passes do not require any fresh leaves.

\subsection{Joining edges at the words}

Let $E$ denote the Euclidean space of the word centers, including
the height coordinate. First work at $\eps=0$. For each link reserve
an isometric copy of $\R^r$ in an auxiliary space perpendicular to $E$.
We can do this in auxiliary dimension $O(r\log(2N))$, so that
\begin{itemize}
\item links sharing a word have perpendicular spaces,
\item for distinct links of indices differing by at most one,
the absolute inner product of vectors in their spaces is at most
$1/4$ times the product of the norms.
\end{itemize}
Indeed, give the links a proper coloring with a bounded number of
colors for the relation of sharing an endpoint. Include the index
modulo three in the color, and use perpendicular spaces for distinct
colors. Within each index and color, choose unit vectors $v$ for
its links in $\R^{C\log(2N)}$, rounding up, with distinct vectors
having absolute inner product at most $1/4$. For completeness,
normalized independent sign vectors in dimension $h$ have probability
at most $2\exp(-h/32)$ of violating the bound for a given pair.
This follows by the exponential moment bound
$(\cosh t)^h\le \exp(ht^2/2)$ on a sum of $h$ independent signs.
A union bound over at most $(3N)^2$ pairs suffices. Use the embedding
$z\mapsto v\otimes z$ for each link, reusing codes at other indices.

At a word, all incident directions of primary and secondary edges are
orthonormal when $\eps=0$. For each link end at that word take
an outward unit vector from its reserved space. At the two ends
of each link use orthogonal vectors in its space, including for a loop. These choices extend the
orthonormal system there.

For small $\eps>0$ choose the outward unit vectors of link ends
near these initial values so that every required pairing with
other link ends and with the existing directions at the word holds.
Here and below we use the following elementary fact. Given independent
vectors close to an orthonormal list and a further perpendicular
unit vector at the initial parameter, one can prescribe small
pairings of a nearby unit vector with the list. Solve for its
projection onto the span by the Gram matrix. Add the normalized
projection of the initial vector onto the orthogonal complement,
scaled to give norm one. This choice is continuous. Apply the
procedure successively at each word. All prescribed pairings
between two existing edges were already made in Lemma~\ref{words},
since there are no consecutive passes.

\subsection{The interior of a link}

We show that the link from $U$ to $V$ can be completed with the
specified directions at its ends. These symbols denote the current
positions in $E$. Write the steps in the direction of travel as
$d_i=h_i+g_i$, with $h_i\in E$ and $g_i\perp E$. The first step $d_1$
is the outward direction at $U$ and the last $d_r$ is the negative
of the outward direction at $V$, both already chosen. Put
\[
             h_i=\frac{V-U-h_1-h_r}{r-2}\quad(2\le i\le r-1).
\]
We need $\sum_i g_i=0$, $|d_i|=1$ and $d_i\cdot d_{i+1}=2\eps^2$
for $1\le i<r$. The sign is positive because the incoming step
points towards the vertex.

To find the Gram matrix of the $g_i$, start with the matrix $C$
of order $r$ having diagonal one, entries zero for neighbors on
the cycle of indices modulo $r$, and $-1/(r-3)$ elsewhere.
Its row sums are zero. On $\ind^\perp$ its least eigenvalue is at
least $1-1/(r-3)$, by writing the adjacency matrix of the
complement of the cycle as $\ind\ind^\top-I-A_{\rm cyc}$.
The new matrix $C'$ must satisfy
\[
 C'_{ii}=1-|h_i|^2,\qquad
 C'_{i,i+1}=2\eps^2-h_i\cdot h_{i+1}\quad(i<r),\qquad
 C'_{1r}=g_1\cdot g_r.
\]
Use symmetry. If $f_i$ is the row sum error to correct, add
$l_i+l_j$ at each remaining position $ij$. To make the row
sums zero we must solve
\[
       (r-4)l_i+\sum_j l_j-l_{i-1}-l_{i+1}=f_i
\]
with cyclic indices. The sum of the $l_i$ is
$\sum_i f_i/(2(r-3))$. Consequently
\[
  (r-6)\|l\|_\infty
  \le \left(1+\frac{r}{2(r-3)}\right)\|f\|_\infty .
\]
This also proves invertibility for $r>6$.

At zero parameter $h_1=h_r=0$ and $g_1\cdot g_r=0$, using
the orthogonal end vectors chosen for each link.
The changes in the prescribed entries are at most
$\beta=D^2/(r-2)^2$. Hence $\|f\|_\infty\le3\beta$ and the
operator norm of $C'-C$ is at most $20\beta$ by the absolute
row sum bound for large $r$. Fix $r$ so large that $20r\beta<1/4$.
Then $C'$ is positive definite on $\ind^\perp$ at zero and remains
so by continuity. The prescribed row sums imply a Gram representation
with $\sum_i g_i=0$.

At zero realize the representation in the reserved space, matching
the two already chosen end vectors. They are independent, and the
$2\times2$ Gram matrix is the prescribed one. The same matching
can be made continuously for small $\eps$, allowing the vectors
to move in the full auxiliary space. Indeed take the positive
square root of $C'$, use a fixed initial embedding, and align the
two end vectors with the required ones by an orthogonal transformation
near the identity. This transformation is obtained by applying
Gram--Schmidt to the two ordered pairs and completing each with
the same initial complementary frame. The steps therefore have
the desired lengths, sum and consecutive dot products.

\subsection{Separation and leaves}

Check separation first at $\eps=0$. In any consecutive block of
$j$ steps, $1\le j\le r-1$, the squared norm of the auxiliary
sum computed with $C$ is
\[
             j-\frac{(j-1)(j-2)}{r-3}
            =1+\frac{(j-1)(r-1-j)}{r-3}.
\]
For $2\le j\le r-2$ this is at least two. Using $C'$ changes it
by at most $20j\beta<1/4$. For $j=1$ at an end and for $j=r-1$
the auxiliary sum has norm exactly one, by the end vectors and
zero total sum. Thus every internal vertex has auxiliary norm
at least one. Only the first and last internal vertices have
norm one. Their projections onto $E$ are $U$ and $V$ respectively.
They are at unit distance from just the intended word centers,
also when $U=V$. Two distinct internal vertices on the same link
that are not consecutive have distance strictly greater than one
by the block estimate.

For different links of indices differing by at most one, auxiliary
vectors $u,v$ of internal vertices satisfy
\[
        |u-v|^2\ge |u|^2+|v|^2-\tfrac12|u||v|
                   \ge \tfrac34(|u|^2+|v|^2)\ge 3/2 .
\]
For more distant indices, the height coordinates differ by at
least four. Indeed the initial height on each path stays between
the two endpoint heights. These checks exclude every unintended
contact involving an internal link vertex.

Each remaining leaf is attached by a unit vector perpendicular
to all spaces used so far at $\eps=0$. At any one parent choose
orthogonal vectors for its leaves. Use distinct vectors at
different parents. This takes only a bounded number of dimensions,
since the number of these leaves at one parent is bounded.
For example choose a distinct rotation of a coordinate frame
at each parent, avoiding the finitely many coincidences.
Leaves at different parents have squared distance strictly
greater than one, by orthogonality to the parent space and the
distinct vectors. They also have distance greater than one from
every vertex other than their parent and the other leaves.
At one parent distinct leaves are at distance $\sqrt2$.
For small $\eps$ use the successive projection construction at each
parent to prescribe all dot products involving the new leaves.
The incident directions before adding these leaves are orthonormal
at zero. The prescribed products between them already hold.
Since the construction is finite, all strict clearances persist
for sufficiently small $\eps>0$.

\begin{proof}[Conclusion of Proposition~\ref{parameters}]
There are $bN$ passes with $k$ steps each and at most $2bN$
links of $r$ steps each. Every step uses a distinct edge.
The assigned edges inside passes are distinct from the walk
edges and from one another. All further assignments use fresh leaves.
The number of vertices is at most $bN+2bN(r-1)+O(rbN)$.
The dimension is at most
$(k+1)a^2+1+O(r\log(2N))+O(1)=O(k)$ with absolute constants.
This proves the proposition.
\end{proof}

\section{From a packing to a history}\label{last}

\begin{proof}[Proof of Lemma~\ref{ref}]
Let $m=2L-1$, and let $z_i$ be the unit normal to the unit-distance
constraint for $e_i$ pointing into the allowed region. For a contact
$AB$ its two nonzero entries are $\pm(q_A-q_B)/\sqrt2$ at $A,B$
respectively, where $q$ is the packing. Thus $B_{ij}=z_i\cdot z_j$
has diagonal one, entries $-\eps^{|i-j|}$ between labels belonging
to a common triple, and zeros elsewhere. In particular $B$ tends
to the identity.

In the linear cone $z_i\cdot y\ge0$ put $f_i=\eps^{1-i}z_i\cdot y$.
At a reflection in face $i$ the slopes satisfy
\[
     (f'_j)^+=(f'_j)^--2B_{ij}\eps^{i-j}(f'_i)^- .
\]
As $\eps\downarrow0$ the coefficient matrix $B_{ij}\eps^{i-j}$
tends to the triangular matrix with diagonal one and entries
$-1$ at $j=i+1$, and at $j=i+2$ for odd $i$, whenever these indices
exist. All other entries vanish. This is the construction of
\cite[eq.~(3.4), Lemma~3.8]{BI}.

Here is the count directly. Begin with $f_1(t)=|t|$.
For each next coordinate the earlier labels in its column with
coefficient $-1$ supply the driving times, namely all of their zeros.
At each such time the slope of the new coordinate must drop by two.
For equally spaced driving times take the distance to the nearest
point of the list of consecutive midpoints, augmented by one point
half a spacing beyond each end. For a single driving time use spacing
one. This piecewise linear function has slopes $\pm1$, reverses
upward at its own zeros and downward at the driving times.
An even label is driven by the preceding odd label. The following
odd label is driven by both, whose zeros alternate at half the
old spacing. If the odd label has $p$ zeros then the even label
has $p+1$ and the next odd label has $2p+2$. Thus the last label
has $3\cdot2^{L-1}-2\ge2^L$ zeros.

Figure~\ref{fig:triple} shows the first three coordinates.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=4.25cm,y=1.08cm,font=\small,line cap=round]
 \foreach \r/\name in {0/1,1/2,2/3}{
  \node[anchor=east,ink] at (-1.04,{-\r+.2}) {$f_{\name}$};
  \draw[ink!35] (-1,{-\r})--(1,{-\r});
 }
 \draw[ink!55,densely dashed] (0,0)--(0,-1.75);
 \foreach \x in {-.5,.5}{\draw[ink!55,densely dashed] (\x,-1)--(\x,-1.75);}
 \draw[sea,very thick](-1,1)--(0,0)--(1,1);
 \draw[rust,very thick](-1,-.5)--(-.5,-1)--(0,-.5)--(.5,-1)--(1,-.5);
 \draw[sea,very thick](-1,-1.75)--(-.75,-2)--(-.5,-1.75)--(-.25,-2)
  --(0,-1.75)--(.25,-2)--(.5,-1.75)--(.75,-2)--(1,-1.75);
 \foreach \x in {-.75,-.25,.25,.75}{\fill[ink](\x,-2)circle(2pt);}
 \foreach \x in {-.5,.5}{\fill[ink](\x,-1)circle(2pt);}
 \fill[ink](0,0) circle(2pt);
 \foreach \x/\v in {-1/-1,-.5/{-1/2},0/0,.5/{1/2},1/1}{
  \node[below,ink] at (\x,-2.08) {$\v$};}
 \node[right,ink] at (1.03,-2.34) {$t$};
\end{tikzpicture}
\caption{The first triple in the limiting system, with separate zero
levels. The dots are zeros and the dashed lines indicate their effects
on later slopes. The third face is hit four times.}
\label{fig:triple}
\end{figure}

Choose a compact time interval containing all these zeros in its
interior. Coincidences of unrelated zeros can be separated in
increasing label order. Given the driving times $s_j$, consecutive
zeros $t_j,t_{j+1}$ of the new coordinate satisfy $t_{j+1}=2s_j-t_j$.
All are affine in its first zero with slopes $\pm1$. Strict alternation
of each coordinate with its driving times persists in a neighborhood
of the initial list by this finite recursion. In that neighborhood
avoid the finitely many forbidden first zeros at each stage, keeping
all previous labels fixed. All counts persist.

Now take $\eps>0$ sufficiently small. Each next hit is a simple first
root with strictly negative incoming derivative, positive outgoing
derivative and strict clearance at the competing faces. Continuity
through the finite sequence preserves the labeled list. The normals
are linearly independent by $B\to I$, so the scaled initial values
and slopes $\eps^{i-1} f_i,\eps^{i-1} f_i'$ can be prescribed as
projections of an initial displacement $y$ and a velocity $v$.
This realizes the list in the linear cone.

Finally keep $\eps$ fixed and start the balls at $q+\sigma y$
with velocity $v$. In time scaled by $\sigma$ the normalized
gap of the pair $AB=e_i$ at scaled displacement $u$ is
\[
 \frac{|q_A-q_B+\sigma(u_A-u_B)|^2-1}{2\sqrt2\,\sigma}
       = z_i\cdot u+\frac{\sigma}{2\sqrt2}|u_A-u_B|^2 .
\]
On bounded flights the gaps converge in $C^1$ to those of the
cone. All unlisted pairs have strict clearance at $q$.
Each simple next root persists. Compactness on the flight away
from its ends and the outgoing derivative at the previous root
exclude any intervening contact. The reflected velocities converge
as well. Induction over the finite list gives one sufficiently
small $\sigma>0$ for the entire history.
\end{proof}

\section{Questions}

\paragraph{Dependence on dimension.}
Is the lower bound \eqref{low} sharp up to an absolute factor in the
exponent? Equivalently, is there an absolute $C$ such that
\[
                 \log M(n,d)\le Cn\min\{d,\log n\}
\]
for every $n,d\ge2$? Even the estimate $M(n,d)\le C_d^n$ for each
fixed $d\ge2$ remains open. The construction in Section~\ref{construct}
cannot yield superexponential growth in fixed dimension by increasing
$L/n$. Its $2L-1$ independent normals all lie in the translation-free
space of dimension $d(n-1)$.

\paragraph{Repeated collisions.}
Is there an absolute $C$ such that a history with $m$ distinct
colliding pairs has at most $\exp(Cm)$ collisions? This would remove
the factor $\ell(m)$ from the exponent in Theorem~\ref{pairs}.
Even a bound of $n^C\exp(Cm)$ on short intervals would imply
$M(n,d)\le C_d^n$ for each fixed $d$. Indeed, on such an interval
$m\le 4^d n/2$, and the reduction in Section~\ref{global} costs
only another factor of $\exp(O(n))$.

\backmatter

\bmhead{Acknowledgements}
We thank Henry Bosch for helpful discussions and technical suggestions.

\newpage
\section*{Statements and Declarations}
% Confirm funding and any relevant financial or non-financial interests before submission.
% \bmhead{Funding}
% \bmhead{Competing interests}

\bmhead{Data availability}
The results are theoretical. No external datasets are required for the proofs.

\bmhead{Use of AI tools}
The author used OpenAI Codex to develop and check mathematical arguments,
run computational tests, and draft and revise the manuscript.
Google Gemini provided feedback on the proofs and exposition.

\end{document}